\RequirePackage{fix-cm}
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.96in,bottom=.98in,headheight=13.6pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[fontsize=10.5pt]{fontsize}
\usepackage{microtype,enumitem,booktabs,tabularx,array,xcolor,needspace}
\usepackage[labelfont=bf,font=small,labelsep=period,margin=5pt]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink,sort&compress]{cleveref}
\usepackage{bookmark}
\definecolor{link}{HTML}{00536B}
\definecolor{ink}{HTML}{1E3442}
\definecolor{blueedge}{HTML}{006781}
\definecolor{orangeedge}{HTML}{AA430E}
\definecolor{grayed}{HTML}{52616D}
\definecolor{lightfill}{HTML}{E6F3F6}
\hypersetup{colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={Parallel (Delta+1)-Edge Coloring with Almost-Linear Work and Subpolynomial Depth},
 pdfsubject={Randomized parallel graph algorithms},
 pdfkeywords={edge coloring, parallel algorithms, MSC 2020 68W10},
 pdfauthor={Nairen Cao and Zihui Liu}}
\bookmarksetup{numbered,open,openlevel=1}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}

\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.85em}
\setlist[enumerate]{label=(\roman*)}
\setlist[description]{font=\normalfont\itshape,leftmargin=1.3em}
\makeatletter
\renewcommand*\l@section[2]{\addpenalty{-\@highpenalty}\vskip .62em plus .08em
 \begingroup\bfseries\@dottedtocline{1}{0em}{1.65em}{#1}{#2}\endgroup}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.65em}{2.5em}}
\makeatother
\newcommand{\continuecontents}{\clearpage\thispagestyle{empty}%
  \noindent{\Large\bfseries Contents\enspace{\normalfont\large\itshape(continued)}}\par\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\newcommand{\miss}{\mathsf{miss}_{\chi}}
\newcommand{\botc}{\perp}
\newcommand{\EE}{\mathbb E}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Loss}{L^{O(1)}}
\newcommand{\budget}{g^{O(1)}}
\newcommand{\fast}{2^{O(\sqrt{\ell}\log\ell)}}
\newcommand{\wtO}{\widetilde O}
\newcommand{\caseF}{\textsf{F}}
\newcommand{\caseW}{\textsf{W}}
\newcommand{\para}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace}
\newcommand{\subpara}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\emph{#1.}\enspace}
\newcommand{\alg}[1]{\textsc{#1}}
\newenvironment{steps}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}\hrule\smallskip
\noindent\textbf{#1}\begin{enumerate}[label=\arabic*.,leftmargin=1.6em]}
{\end{enumerate}\smallskip\hrule\end{minipage}\par\medskip}
\tikzset{vertex/.style={circle,inner sep=0pt,minimum size=4.5pt,fill=ink,outer sep=0pt},
 edge/.style={line width=1.05pt,draw=blueedge},
 gap/.style={line width=1pt,draw=grayed,dash pattern=on 3pt off 2pt},
 tag/.style={fill=white,inner sep=1.2pt,font=\small},
 head/.style={font=\small\bfseries,text=ink},
 move/.style={-Stealth,draw=orangeedge,line width=.85pt},
 aux/.style={-Stealth,draw=grayed,dash pattern=on 2.5pt off 1.6pt,line width=.85pt},
 disc/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=17pt,font=\small}}
\title{Parallel $(\Delta+1)$-Edge Coloring with\\[3pt]
  Almost-Linear Work and Subpolynomial Depth}
\author{%
  \begin{tabular}{@{}c@{\hspace{3.4em}}c@{}}
    Nairen Cao & Zihui Liu\\[1pt]
    {\small\ttfamily\href{mailto:caonairen@sufe.edu.cn}{caonairen@sufe.edu.cn}} &
    {\small\ttfamily\href{mailto:240320049@fzu.edu.cn}{240320049@fzu.edu.cn}}
  \end{tabular}}
\date{December 16, 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries \@title\par}
    \vspace{8pt}
    {\large \@author\par}
    \vspace{4pt}
    {\normalsize Shanghai University of Finance and Economics, Shanghai, China\par}
    \vspace{5pt}

    {\normalsize \@date\par}
  \end{center}}
\makeatother

\begin{document}
\pagenumbering{roman}
\pagestyle{empty}
\pdfbookmark[0]{Parallel (Delta+1)-Edge Coloring with Almost-Linear Work and Subpolynomial Depth}{title}
\maketitle

\begin{abstract}
Vizing's theorem states that every $n$-vertex, $m$-edge simple graph of maximum degree $\Delta$ admits a $(\Delta+1)$-edge coloring. For $\Delta\ge2$, Assadi et al.\ gave a randomized sequential algorithm running in $O(m\log\Delta)$ time (\hyperlink{cite.ABB25}{STOC 2025}) and a deterministic one running in $m^{1+o(1)}$ time (\hyperlink{cite.ABB26}{SODA 2026}).

The randomized parallel algorithm of \hyperlink{cite.FM}{Fineman and Mohammadi (2026)} uses $\wtO(m\Delta^2)$ work and $\wtO(\Delta^2)$ depth. For polylogarithmic $\Delta$ this gives near-linear work and polylogarithmic depth. For $\Delta=n^{\Omega(1)}$, the work bound exceeds the sequential time bound by a polynomial factor.

We give a randomized parallel algorithm for $(\Delta+1)$-edge coloring that uses $m^{1+o(1)}$ work and $n^{o(1)}$ depth with high probability. It is work-efficient up to a subpolynomial factor for every maximum degree.

\end{abstract}

\pdfbookmark[0]{Contents}{contents}
\begingroup
\fontsize{10.8pt}{13.1pt}\selectfont
\tableofcontents
\endgroup
\clearpage
\pagestyle{fancy}
\bookmarksetup{startatroot,depth=2}
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

A proper edge coloring of a graph assigns distinct colors to any two edges that share an endpoint. A vertex of degree $\Delta$ forces the use of at least $\Delta$ colors. Vizing's theorem~\cite{Vizing} asserts that for simple graphs one additional color always suffices. We study the parallel complexity of finding such a coloring.

Let $n$, $m$, and $\Delta$ denote the number of vertices, the number of edges, and the maximum degree, respectively. For nearly four decades, the fastest algorithms for $(\Delta+1)$-edge coloring ran in $\wtO(m\sqrt n)$ time~\cite{Arj,GNK,Sin}. A sequence of recent advances~\cite{BCCS,Assadi,BCSZ} culminated in the randomized $O(m\log\Delta)$-time algorithm of Assadi et al.~\cite{ABB25} for $\Delta\ge2$. Their deterministic algorithm~\cite{ABB26} runs in $m\cdot 2^{O(\sqrt{\log\Delta})}\log n=m^{1+o(1)}$ time. Thus the sequential cost is close to that of writing down the coloring, even when $\Delta$ is large.

The degree dependence is more pronounced in parallel. The randomized algorithm of Fineman and Mohammadi~\cite{FM} uses $\wtO(m\Delta^2)$ work and $\wtO(\Delta^2)$ depth. Consider what happens as $\Delta$ grows from $\log n$ to $\sqrt n$. The sequential time bound of~\cite{ABB25} grows from $O(m\log\log n)$ to $O(m\log n)$. Over the same range, the parallel work bound grows from $\wtO(m)$ to $\wtO(mn)$, and the depth bound from polylogarithmic to $\wtO(n)$. This leads to the following question.

\begin{center}
\begin{minipage}{.91\linewidth}\centering\itshape
How much parallel speedup can we obtain for $(\Delta+1)$-edge coloring while keeping the total work close to the best sequential running time?
\end{minipage}
\end{center}

We obtain the following result.

\begin{theorem}\label{thm:main}
There is a randomized CRCW PRAM algorithm that computes a $(\Delta+1)$-edge coloring of any $n$-vertex $m$-edge simple graph of maximum degree $\Delta$. With high probability, its work $W$ and depth $S$ satisfy
\[
 W=m\cdot 2^{O(\log n/\sqrt{\log\log n})}=m^{1+o(1)},\qquad
 S=2^{O(\log n/\sqrt{\log\log n})}=n^{o(1)} .
\]
\end{theorem}

Here $n$ counts the nonisolated vertices in the input edge list, so $n\le 2m$. The work and depth bounds hold simultaneously with probability $1-n^{-\omega(1)}$.

Since writing down the coloring takes $\Omega(m)$ operations, our algorithm is work-efficient up to a subpolynomial factor. By the standard work--depth bound, its running time on $p$ processors is $O(W/p+S)=(m/p+1)n^{o(1)}$. Thus, for any constant $0<\varepsilon<1$, we obtain a running time of $m^{\varepsilon+o(1)}$ on $m^{1-\varepsilon}$ processors.

Our main technical contribution is a parallel algorithm for extending a partial edge coloring. A single extension may require recoloring a path of length $\Theta(n)$. Such a path is easy to find in parallel once we know its two colors. The challenge is to select many extensions whose paths we can find and recolor together. We show how to make this selection by searching among the possible rotations of Vizing fans.

\subsection{Previous Work on Parallel Edge Coloring}\label{sec:related}

Karloff and Shmoys~\cite{KS} gave a deterministic parallel algorithm for Vizing's theorem. Their approach is to find many uncolored edges whose recolorings can be performed simultaneously. Liang, Shen, and Hu~\cite{LSH} split the graph into subgraphs of small degree and face a similar problem when merging two colorings. Each merge produces surplus colors, and eliminating a color requires recoloring all the edges of a matching.

A key step in these algorithms is to interchange two colors along an alternating path. Khuzman and Elkin~\cite{KE} process many paths for the same pair of colors. Fineman and Mohammadi~\cite{FM} allow several pairs in one round by choosing a matching on the colors. Each edge then belongs to at most one of the corresponding two-color subgraphs. \Cref{tab:pram} compares the resulting bounds.

\begin{table}[!htb]
\centering\small
\caption{Work and depth of parallel algorithms for $(\Delta+1)$-edge coloring. Here $\wtO$ suppresses polylogarithmic factors in $n$.}\label{tab:pram}
\renewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Algorithm & Type & Work & Depth\\
\midrule
Karloff--Shmoys~\cite{KS} & Det. & $\wtO(m\Delta^8)$ & $\wtO(\Delta^7)$\\
Liang--Shen--Hu~\cite{LSH} & Det. & $\wtO((n\Delta^3+n^2)\Delta^{9/2})$ & $\wtO(\Delta^{9/2})$\\
Khuzman--Elkin~\cite{KE} & Det. & $\wtO(m\Delta^5)$ & $\wtO(\Delta^4)$\\
Fineman--Mohammadi~\cite{FM} & Det. & $\wtO(m\Delta^3)$ & $\wtO(\Delta^3)$\\
Fineman--Mohammadi~\cite{FM} & Rand. & $\wtO(m\Delta^2)$ & $\wtO(\Delta^2)$\\
\midrule
\Cref{thm:main} & Rand. & $m^{1+o(1)}$ & $n^{o(1)}$\\
\bottomrule
\end{tabular*}
\end{table}

With a larger palette, Liang, Havas, and Street~\cite{LHS} obtained polylogarithmic depth using $O(m+n)$ processors and $\lceil c\Delta\rceil$ colors for any fixed $1<c\le 3/2$. Ghaffari and Grunau~\cite{GG} gave a deterministic algorithm using $\wtO(m)$ work and polylogarithmic depth for $\Delta+\wtO(\sqrt{\Delta})$ colors.

\Needspace{7\baselineskip}
\subsection{Additional Related Work}\label{sec:additional}

For \emph{sequential} $(\Delta+1)$-edge coloring, Sinnamon~\cite{Sin} achieved $O(m\sqrt n)$ time and Bhattacharya et al.~\cite{BCPS} obtained density-sensitive bounds. Assadi~\cite{Assadi} gave an $\wtO(n^2)$ expected-time algorithm, which is near-linear on dense graphs. Independently, Bhattacharya et al.~\cite{BCCS} obtained $\wtO(mn^{1/3})$ time by arranging for the uncolored edges to have a small vertex cover. Shorter multi-step Vizing chains led to an $\wtO(mn^{1/4})$ bound~\cite{BCSZ}. For bipartite multigraphs, Cole, Ost, and Schirra~\cite{COS} gave a deterministic $O(m\log\Delta)$-time algorithm for $\Delta$-edge coloring for $\Delta\ge2$.

In the \emph{fully dynamic} setting, Christiansen~\cite{Christ} deterministically maintains a $\lceil(1+\varepsilon)\Delta\rceil$-edge coloring in $n^{o(1)}$ amortized update time for fixed $\varepsilon>0$, where $\Delta$ is the current maximum degree. For a fixed degree bound $\Delta\ge\Delta_\varepsilon$, Ghaffari and Peng~\cite{GP} achieve $\poly(1/\varepsilon)$ worst-case expected update time against an oblivious adversary using at most $(1+\varepsilon)\Delta$ colors, with $\Delta_\varepsilon=O(\varepsilon^{-2}\polylog(1/\varepsilon))$.

In \emph{online} edge coloring each edge must receive its final color on arrival. Given $\Delta=\omega(\log n)$, Blikstad et al.~\cite{BSVW24} achieved $(1+o(1))\Delta$ colors with randomization. They subsequently obtained this bound deterministically in the same regime and with randomization for known $\Delta=\omega(\sqrt{\log n})$ against an oblivious adversary~\cite{BSVW}. In the \emph{W-streaming} model one may buffer edges before writing their colors to an output stream. With one pass and $\wtO(n)$ space, Saneian and Behnezhad~\cite{SB} obtained $O(\Delta^{3/2})$ colors with high probability. Chechik, Chen, and Zhang~\cite{CCZ} obtained $\wtO(\Delta^{4/3+\varepsilon})$ colors deterministically for any fixed $\varepsilon>0$.

In \emph{distributed} computing, Bernshteyn~\cite{Bern} gave a deterministic $\poly(\Delta,\log n)$-round algorithm for $(\Delta+1)$-edge coloring in the \textsc{Local} model. Brandt, Narayanan, and Nolin~\cite{BNN} obtained $\wtO(\poly(\Delta)\log^5 n)$ rounds in \textsc{Congest}. On bipartite graphs, Bourreau, Brandt, and Narayanan~\cite{BBN} obtained a deterministic $O(f(\Delta)\log n)$-round \textsc{Local} algorithm that does not require the bipartition as input.

\subsection{Organization}
We give a technical overview in \cref{sec:overview} and fix notation in \cref{sec:prelim}. \Cref{sec:reduction} reduces \cref{thm:main} to a color extension theorem. \Cref{sec:prepare,sec:search} find the extensions, and \cref{sec:local,sec:augment} carry them out. \Cref{sec:batch} proves the parallel recoloring lemmas used in this argument.


\section{Technical Overview}\label{sec:overview}

Let $H$ be a graph with $M$ edges and maximum degree $D$, and let $q=D+1$. A central step in the sequential algorithms for Vizing's theorem~\cite{GNK,ABB25,ABB26} is to color the last $O(M/D)$ edges. To see why, split $H$ by an Euler partition into two subgraphs of maximum degree at most $D/2+1$. Coloring them recursively in parallel on disjoint palettes uses at most $D+4$ colors. Discarding the smallest color classes until $q$ remain leaves $O(M/D)$ uncolored edges.

We can afford to examine all $q$ colors at each of these edges. Tracing a separate alternating path for every choice, however, can be expensive. We use the local choices to select many extensions before finding their paths.

\subsection{Color Extension on Stars}\label{sec:overview-rec}

We choose the edges to leave uncolored \emph{before} the Euler partition. Following Bhattacharya et al.~\cite{BCCS}, we set aside the edges incident to a random set $C$ of centers. For large $D$, sampling at rate $\Theta(\log n/D)$ lets us lower the maximum degree by at least four, enough for the two recursive colorings to fit in $[q]$. Assign each edge set aside to one of its endpoints in $C$. We obtain $\lambda$ uncolored edges arranged in stars with $\lambda q=\wtO(M)$. Crucially, each vertex is adjacent to only $O(\log n)$ centers.

We can thus partition $C$ into $O(\log n)$ independent sets. Focus on one such set with one uncolored edge per center. A color is missing at a vertex if no incident edge has that color. If $xp$ is uncolored and $p$ misses the color of $xa$, we can give this color to $xp$ and uncolor $xa$. Repeating gives a \emph{fan rotation}. Its list of leaves records the possible positions of the uncolored edge.

Two rotations may assign the same color at a common leaf. Requiring disjoint lists can be costly, since every pair of lists could meet at a different leaf. Instead, stop both rotations at a common leaf $w$ minimizing the sum of its positions on the two lists. The prefixes strictly before $w$ are disjoint, and both rotations only remove colors at $w$ (\cref{fig:meet}). We call the resulting pair of uncolored edges a \emph{wedge}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\idx in {0/0,7.55/1}{
  \begin{scope}[shift={(\offset,0)}]
    \foreach \v/\i in {p/0,a/1,w/2,b/3,r/4}
      \coordinate (\v) at (1.28*\i,0);
    \coordinate (x) at (1.28,1.16); \coordinate (y) at (3.84,1.16);
    \ifnum\idx=0
      \draw[gap] (x)--(p) (y)--(r);
      \foreach \v/\u/\col in {x/a/1,x/w/2,y/b/3,y/w/4}
         \draw[edge] (\v)--node[tag]{$\col$}(\u);
    \else
      \draw[gap] (x)--(w)--(y);
      \foreach \v/\u/\col in {x/p/1,x/a/2,y/b/4,y/r/3}
         \draw[edge] (\v)--node[tag]{$\col$}(\u);
    \fi
    \foreach \v in {x,y}{\node[vertex] at (\v){}; \node[above=2pt] at (\v){$\v$};}
    \foreach \v in {p,a,w,b,r}{\node[vertex] at (\v){}; \node[below=2pt] at (\v){$\v$};}
    \ifnum\idx=1 \draw[orangeedge,thick] (w) circle (4.1pt); \fi
  \end{scope}}
\draw[move] (5.70,.63)--node[above,font=\footnotesize]{rotate}(6.99,.63);
\end{tikzpicture}
\caption{Rotating two fans to $w$. Dashed edges are uncolored. The colors $1,2,3,4$ are missing at $p,a,r,b$, respectively. The rotations preserve the missing colors at $x$ and $y$. Only fan edges are shown.}\label{fig:meet}
\end{figure}

Suppose $x,y$ miss a common color $\beta$. Since $w$ now has two uncolored edges, it misses some $\alpha\ne\beta$. This is a $u$-fan~\cite{GNK,ABB25}. In the subgraph of colors $\alpha,\beta$, each component is a path or an even cycle and each of $w,x,y$ has degree at most one. Hence the component of $w$ contains at most one of $x,y$. Interchanging the two colors on it, a \emph{flip}, makes $\beta$ available at $w$ and at least one of $x,y$. We color exactly one edge, even if both are eligible, since they share $w$.

\subsection{Searching for Augmentations}\label{sec:overview-count}

The difficulty is to find two centers that can be made to miss a common color. We form a graph $J$ on the centers in which an edge represents a \emph{possible} meeting of two fans. We search in $J$ before rotating either fan. A successful search allows us to color one more edge, an \emph{augmentation}.

Consider the spoke $xa$ of color $1$ in the left panel of \cref{fig:meet}. Its predecessor $p$ misses $1$. Suppose we can make $y$ miss $1$ as well. If $x$ misses $7$, flip the $\{1,7\}$-component of $x$.
\begin{itemize}
\item If the component avoids $p$, then $x$ and $p$ both miss $1$. Color $xp$ with $1$.
\item If it reaches $p$, it cannot reach $y$. Now $x,y$ both miss $1$. The spoke $xa$ has changed to $7$, but $p$ now misses $7$, so we can still rotate both fans to $w$ and use the wedge.
\end{itemize}

Suppose instead that $y$ uses $1$ on an edge $yu$ outside the fans and $u$ misses $5$. Recoloring $yu$ with $5$ would free $1$ at $y$. We pass a request for $5$ to a new neighbor $z$ of $y$ in $J$. If $z$ uses $5$, we can continue from $z$.

To see how the search ends, suppose $z$ misses $5$ and $y$ misses $6$, with neither color on the three fans. Flip the $\{5,6\}$-component of $y$. If it avoids $z$, we can use the meeting of $y,z$. Otherwise it avoids $u$, so we can recolor $yu$ with $5$ and return to $x,y$. This is the general pattern. We search forward and perform the recolorings backward.

\para{Bounding the work}
We start a search from every colored spoke and group requests by the center and color they ask for. Two distinct vertices missing the requested color can play the roles of $u,z$ above. Pair off such requests to obtain augmentations and keep one continuing path per remaining center--color pair. Merging loses only a logarithmic factor. For each remaining pair the requests have a common source with $O(\log n)$ neighboring centers, each determining at most one request (\cref{cl:key}).

With $h$ centers, at most $hq\le\lambda q=\wtO(M)$ paths continue per level. Our prefix selection lemma gives either many disjoint fans or enough meetings for about $g=n^{o(1)}$ continuations per path. Unless we find many augmentations, the number of paths grows by nearly this factor and soon exhausts the $hq$ possible pairs.

Suppose each fan has $R$ colored spokes. We may discard a request if the edge to be recolored meets a fan leaf. After merging, we lose at most one request per edge from a center to such a leaf, or $O(hR\log n)$ in total. One start per center gives only about $hg$ requests. All $R$ starts give about $hRg$, enough to absorb the loss. The factor $R$ cancels when we select compatible augmentations (\cref{eq:cancel}).

With many uncolored edges at a center, we form edge-disjoint wedges in advance. A center with $b$ uncolored edges starts searches from $b$ distinct missing colors. Augmentations can now share a center by using distinct wedges and missing colors there.

\subsection{Recoloring in Parallel}\label{sec:overview-types}

Even disjoint fans may need overlapping alternating paths. Following~\cite{FM}, we require the distinct color pairs to form a matching. Each edge then belongs to at most one two-color subgraph. We find the components in parallel and flip each selected component once. But if equally many requests use each of $\{1,2\},\ldots,\{1,q\}$, a matching serves at most a $1/(q-1)$ fraction.

We change the pairs using the color-type sparsification of Assadi et al.~\cite{ABB26}. A flip can replace one missing color by another. We arrange the colors in two arrays and use flips within columns to bring the two colors of a request to corresponding rows. Repeating on pairs of rows reduces the number of possible partners of each color.

We must also preserve the rotations. In our example the flip changed the color of $xa$ and the missing color at $p$ together. Changing only one could invalidate the rotation. We randomize the positions of the fans before exposing each alternating path. This limits the number of rotations a path can disrupt, independently of its length (\cref{sec:batch}).

An extension colors an $n^{-o(1)}$ fraction of the designated edges in $Mn^{o(1)}$ work and $n^{o(1)}$ depth. Thus $n^{o(1)}$ extensions suffice. At each recursion level the subgraphs are edge-disjoint and run in parallel, giving \cref{thm:main}.

\Needspace{10\baselineskip}
\section{Preliminaries}\label{sec:prelim}

Logarithms are base two, $\ell=\lceil\log(n+2)\rceil$ for the original $n$, and $\wtO$ hides polylogarithmic factors in $n$. Except for individual trials, our bounds hold with probability $1-n^{-\omega(1)}$ (\cref{sec:trials,sec:success}).

\subsection{Partial Colorings and Alternating Paths}

Let $H$ have $M$ edges, maximum degree $D$, and $q=D+1$. A partial edge coloring $\chi$ assigns each edge a color in $[q]=\{1,\ldots,q\}$ or the symbol $\botc$ for an uncolored edge. Incident colored edges have distinct colors. Write $\miss(v)$ for the colors missing at $v$~\cite{ABB25,ABB26}. If $s$ incident edges are uncolored, $|\miss(v)|\ge s+1$. An \emph{augmentation} colors one additional edge.

For $\alpha\ne\beta$, the spanning subgraph $H_{\alpha,\beta}$ of these two colors consists of maximal alternating paths, even cycles, and isolated vertices (paths of length zero). A \emph{flip} interchanges the colors on a component, preserving properness.

A \emph{mark} $(v,c)$ records a missing color $c$ at $v$. Flips \emph{transport} marks by the same transposition, even at isolated vertices. Distinct marks stay distinct. Each component admits at most two marks of its two colors, one per endpoint or both at an isolated vertex.

\Needspace{7\baselineskip}
\begin{lemma}[Three vertices]\label{lem:three}
Let $p,u,v$ be distinct with marks $(p,\alpha),(u,\beta),(v,\beta)$, where $\alpha\ne\beta$. Flipping the component of $p$ makes $p$ and at least one of $u,v$ miss $\beta$. Under independent fair flips of the components, the mark at $p$ agrees with one at $u$ or $v$ with probability at least $1/2$.
\end{lemma}
\begin{proof}
All three vertices have degree at most one in $H_{\alpha,\beta}$, so some $v'\in\{u,v\}$ lies outside the component of $p$. Under independent flips the marks at $p,v'$ agree exactly when one of their components flips.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Vizing Fans and \texorpdfstring{$u$}{U}-Fans}\label{sec:rotations}

\begin{definition}[Fan {\cite{MG,KE}}]\label{def:fan}
A \emph{fan} $F=(x;v_0,\ldots,v_r)$ centered at $x$ consists of distinct neighbors $v_0,\ldots,v_r$ of $x$ such that $\chi(xv_0)=\botc$ and
\[
 c_i=\chi(xv_i)\in\miss(v_{i-1})\qquad (1\le i\le r).
\]
Its leaves are the $v_i$, its spokes are the edges $xv_i$, and its \emph{length} is the number $r$ of colored spokes. The predecessor of the $c_i$-spoke is $v_{i-1}$.
\end{definition}

To \emph{rotate} $F$ to $v_j$, give $xv_{i-1}$ color $c_i$ for $1\le i\le j$ and uncolor $xv_j$ simultaneously. Each new color was missing at its destination leaf. A rotation preserves the colors missing at $x$ and leaves a fan starting at $v_j$.

To construct a maximal fan, choose a missing color at each successive leaf and follow the spoke of that color at $x$. Stop if the color is missing at $x$ or the next leaf would be repeated. Maximality is with respect to these choices. The first case allows a direct augmentation by rotating to the last leaf. In the second, the last leaf requests the color $\beta$ of an earlier spoke. Rotating to its predecessor leaves a \emph{closed fan}
\begin{equation}\label{eq:closed}
 (x;y,u_0,\ldots,u_t),\qquad \chi(xu_0)=\beta,\qquad
 \beta\in\miss(y)\cap\miss(u_t),\qquad t\ge1.
\end{equation}
Here $t\ge1$ since the last leaf cannot request its own incident color. We use two positions of this fan, the one displayed and the one obtained by rotating to $u_t$. \Cref{sec:closed-conf} gives the parallel procedure for choosing between them.

\begin{definition}[$u$-fan {\cite{GNK,ABB25}}]\label{def:ufan}
Let $p,u,v$ be distinct vertices and let $\alpha\ne\beta$. An \emph{$\{\alpha,\beta\}$-primed $u$-fan} $f=(p,u,v,\alpha,\beta)$ consists of two uncolored edges $pu,pv$ with
\[
       \alpha\in\miss(p),\qquad \beta\in\miss(u)\cap\miss(v).
\]
Its center is $p$ and its leaves are $u,v$. The assigned colors are $c_f(p)=\alpha$ and $c_f(u)=c_f(v)=\beta$. Its \emph{color type} is the unordered pair $\{\alpha,\beta\}$.
\end{definition}

To \emph{activate} $f$, flip the component of $p$ in $H_{\alpha,\beta}$. By \cref{lem:three}, at least one of $pu,pv$ can receive $\beta$. We color exactly one such edge. A color already missing at both endpoints of an uncolored edge also permits a direct augmentation.

\begin{definition}[Separable collection {\cite{ABB25,ABB26}}]\label{def:separable}
A collection of $u$-fans is \emph{separable} if the $u$-fans are edge-disjoint and any two $u$-fans $f,f'$ sharing a vertex $v$ satisfy $c_f(v)\ne c_{f'}(v)$.
\end{definition}

For other objects we likewise require disjoint sets of edges to be colored and disjoint sets of marks. Two color types are \emph{compatible} if they are equal or disjoint. A collection of types is compatible if this holds for every pair. When the roles of the colors matter, we write $(\alpha,\beta)$ with the center color first.

\section{The Main Algorithm (Proof of Theorem~\ref{thm:main})}\label{sec:reduction}
\sectionmark{The Main Algorithm}

We reduce \cref{thm:main} to an extension theorem on stars. Assign each uncolored edge to one endpoint, its \emph{center}. A rotation at $x$ transfers this designation to the new uncolored spoke at $x$. An augmentation removes a designation.

The search will have at most $d$ levels and branching factor at most $2g$, where
\begin{equation}\label{eq:param}
 d=\lceil\sqrt{\log(\ell+2)}\rceil,\qquad g=2^{\lceil 2\ell/d\rceil}.
\end{equation}
Thus $g^{O(1)}=2^{O(\log n/\sqrt{\log\log n})}$. We explain the choice of $d$ in \cref{sec:trade}.

\begin{theorem}[Extension]\label{thm:ext}
Let $H$ have $M$ edges, maximum degree $D$, and a partial $q$-edge coloring, where $q=D+1>g^4$. Let $X$ be an independent set of designated centers with
\[
 B=\max_{v\in V(H)} |N_H[v]\cap X|=O(\ell).
\]
Suppose that $\lambda>0$ uncolored edges are designated to $X$ and $\lambda q=O(M\ell)$. In $M\budget$ work and $\budget$ depth we can reduce their number by at least $\lambda/\budget$. Every remaining designation stays at its original center. Other uncolored edges stay uncolored and in place.
\end{theorem}

\subsection{The Algorithm \alg{Edge-Color}}
We use the Euler partition of Gabow et al.~\cite{GNK} and set aside edges incident to sampled vertices, as in the star construction of Bhattacharya et al.~\cite{BCCS}. For \cref{thm:ext} we need control of both the number of centers in each neighborhood and the sum of their degrees.

\begin{steps}{\alg{Edge-Color}$(H)$}
\item If $H$ has no edges, return. If $q\le g^4$, use the small-degree algorithm of \cref{sec:base}.
\item Choose a set $C$ of centers. Set aside every edge meeting $C$ and designate one of its endpoints in $C$.
\item Split the remaining edges into two subgraphs of maximum degree at most $\lfloor D/2\rfloor-1$. Color them recursively in parallel on disjoint palettes.
\item Partition $C$ into $O(\ell)$ independent sets. While an edge is uncolored, apply \cref{thm:ext} to a class responsible for the most uncolored edges.
\end{steps}

For $q\le g^4$, the algorithm of \cref{sec:base} uses $M\poly(q,\ell)$ work and $\poly(q,\ell)$ depth. Both bounds fit the claimed costs. We henceforth assume $q>g^4$.

\para{Choosing the Centers}
Include each vertex independently with probability $p=128\ell/D$. A vertex of degree at least $D-3$ has at least $64\ell$ sampled neighbors in expectation. Chernoff bounds give the first two conditions below with probability $1-o(1)$. Since $\EE\sum_{x\in C}\deg_H(x)=2pM$, Markov's inequality gives all three simultaneously with constant probability.
\begin{equation}\label{eq:centers}
 \Delta(H-C)\le D-4,\quad
 \max_v |N_H[v]\cap C|\le 512\ell+1,\quad
 \sum_{x\in C}\deg_H(x)\le16pM .
\end{equation}
We resample until all three conditions hold. The last inequality gives $\lambda_0q=O(M\ell)$ for the initial number $\lambda_0$ of uncolored edges, even if the degrees vary widely.

\para{The Euler Partition}
In each component, join a new vertex to all odd-degree vertices, if any. Alternate the two parts along an Euler tour, starting at the new vertex when present, and delete the auxiliary edges. At a vertex of residual degree $k$ each part receives at most $\lceil k/2\rceil$ edges, except that the start of an odd-length tour in an all-even component can receive $k/2+1$. Thus each child has maximum degree at most
\[
 \lfloor (D-4)/2\rfloor+1=\lfloor D/2\rfloor-1 .
\]
The sum of the two palette sizes is at most $2\lfloor D/2\rfloor$. We can therefore combine the recursive colorings within $[q]$.

\subsection{Analysis of \alg{Edge-Color}}

\begin{proof}[Proof of \cref{thm:main}]
The graph on $C$ has maximum degree at most $512\ell$. Repeatedly removing a maximal independent set gives $O(\ell)$ classes, since each remaining vertex loses a neighbor at every step. With $\lambda$ uncolored edges left, some class is responsible for $\Omega(\lambda/\ell)$ of them. The hypotheses of \cref{thm:ext} persist by \eqref{eq:centers} and the designation rule. Each iteration therefore colors at least $\lambda/g^{C_0}$ additional edges for an absolute constant $C_0$. After $t$ iterations at most $M\exp(-t/g^{C_0})$ edges remain, so $O(g^{C_0}\ell)$ iterations suffice.

Recomputing the coloring data and counts takes $\wtO(M)$ work and polylogarithmic depth per iteration. At each level of the recursion the subgraphs are edge-disjoint and run in parallel, and the maximum degree halves at every step. The total work is $m\budget$ and the depth is $\budget$. Applying \eqref{eq:param} proves the bounds. \Cref{sec:success} gives the probability and verification argument.
\end{proof}

\Needspace{15\baselineskip}
\subsection{The Subroutine \alg{Extend-Coloring}}\label{sec:extend-call}

We next describe the algorithm for \cref{thm:ext}. Throughout its execution $q>g^4$. The count at a center includes only the uncolored edges assigned to it. The algorithm either colors sufficiently many edges while constructing the search graph or invokes \alg{Find-Certificates} on that graph.

\begin{steps}{\alg{Extend-Coloring}$(H,\chi,X)$}
\item Count the uncolored edges at each center. If centers with counts at most $g^4$ account for at least half of them, select one edge per such active center (case \caseF). Otherwise select a dyadic class of larger counts (case \caseW).
\item Construct the fan lists. Either augment a large enough subcollection and return, or build the graph $J$ of possible meetings in case \caseF\ or existing wedges in case \caseW.
\item Run \alg{Find-Certificates} on $J$ without changing the coloring. Stop at the first level that certifies sufficiently many augmentations.
\item Select a compatible subcollection of the certificates. Group them by the required recoloring operation and keep a largest class.
\item Process this class in parallel. At each step either finish the augmentation or propagate a missing color back one step. Return the resulting coloring and the updated designations.
\end{steps}

\Cref{sec:prepare} gives the construction in Steps~1--2. \Cref{sec:search} implements Steps~3--4. In Step~5, each recoloring uses the coloring left by the preceding one. We develop the required operations in \cref{sec:local} and prove \cref{thm:ext} in \cref{sec:augment}.


\section{Constructing the Search Graph}\label{sec:prepare}

Let $X,\lambda,B$ be as in \cref{thm:ext}. The search graph $J$ has a vertex for each retained center. In the fan case \caseF, an edge of $J$ specifies two fans that we can rotate to a common leaf. In the wedge case \caseW, we perform the rotations during the construction and record the resulting pair of uncolored edges. Both constructions use a selection lemma for ordered lists.

Write $L=2^{\ell/d^2}$ for the factor that accounts for losses in the number of available choices. We use
\begin{equation}\label{eq:scales}
 g^d\ge (n+2)^2,\qquad L^{O(1)}=g^{o(1)},\qquad L^{O(d)}=g^{O(1)} .
\end{equation}
By \eqref{eq:scales}, a loss of $\Loss$ at each level contributes only a factor polynomial in $g$ overall.

\subsection{Selecting Prefixes of Fans}\label{sec:cross-star}

Represent a fan by its ordered list of leaves. We may select a list in its entirety or pair it with another list at a common element, the \emph{meeting point}. Each list participates at most once. For a paired list the \emph{strict prefix} consists of the elements before the meeting point. For an entire list it consists of all its elements. We require all selected strict prefixes to be disjoint, including the two prefixes of each pair.

\Needspace{12\baselineskip}
\begin{lemma}[Selecting prefixes]\label{lem:prefix}
Consider $h\ge1$ lists of total length $T$. Assume $h+T$ is polynomial in $n$ and each element belongs to at most $B=O(\ell)$ lists. Both tasks below take $(1+BT+hg)\Loss$ work and $\Loss$ depth.
\begin{enumerate}
\item We can select $h/\Loss$ entire lists or pairs, counted together. In addition, no meeting point lies in a selected strict prefix. Different pairs may meet at the same point.
\item We can find either $h/(g\Loss)$ disjoint entire lists, or prefixes of a subset of the lists whose intersection graph $K$ has maximum degree at most $g\Loss$ and contains a simple subgraph $J$ with $\Delta(J)\le g$ and $|E(J)|\ge hg/\Loss$.
\end{enumerate}
\end{lemma}

The first selection can be rotated immediately. Each strict prefix has private leaves. Several pairs can stop at the same leaf since rotations only remove colors there, as in \cref{fig:meet}. For the second selection we use $J$ to search for partners and $K$ to exclude all conflicts among the selected lists. \Cref{sec:prefix} proves the lemma.

For disjoint fans the relevant distinction is how many colors they use. Set
\begin{equation}\label{eq:cutoff}
 \eta=2^{\lceil\sqrt{\ell}\rceil}, \qquad r_*=\lfloor q/\eta^4\rfloor .
\end{equation}
A fan is \emph{short} if it has at most $r_*$ colored spokes. Even $O(d+1)$ short fans together use fewer than $q/\eta^2$ colors. This is the bound needed for the recolorings in \cref{sec:local}.

\begin{lemma}[Disjoint fans]\label{lem:disjoint}
Suppose $f$ independent centers with $fq=O(M\ell)$ and neighborhood bound $B=O(\ell)$ have pairwise disjoint leaf lists, one fan per center. Each fan either has a direct augmentation, is maximal, or has at least $r_*$ colored spokes. We can augment $f/\Loss$ times in $M\Loss$ work and $\Loss$ depth.
\end{lemma}

For a longer fan we use its many spokes to change the color missing at its center. \Cref{sec:long} gives the proof.

\subsection{The Fan Case}\label{sec:faninput}

If centers responsible for at most $g^4$ uncolored edges account for at least $\lambda/2$ edges, take one edge at each of these centers with a positive count. We have $h\ge\lambda/(2g^4)$ centers and $hq\le\lambda q$. Construct a fan at each center and stop at the first direct augmentation, repeated leaf, or $r_*$ colored spokes. Apply \cref{lem:prefix}(ii) to the leaf lists. The disjoint alternative finishes by \cref{lem:disjoint}. Otherwise retain the indicated prefixes, including the meeting leaves.

We group the remaining fans by length to control the number of starting colors. First remove edges of $J$ incident to fans of length zero. There are at most $hB$ such edges, since a length-zero fan contains just one leaf. Partition positive lengths into dyadic intervals. Keep the most frequent unordered pair of endpoint intervals, possibly equal. Drop isolated vertices of the resulting graph and restrict $K$ to the remaining fans. The resulting $J$ has
\begin{equation}\label{eq:fanprep}
 e=|E(J)|\ge hg/\Loss,\qquad
 \Delta(J)\le g,\qquad \Delta(K)\le g\Loss .
\end{equation}
If the longer interval is $[R,2R)$, every edge has an endpoint with at least $R$ colored spokes and each fan has at most $2R$ leaves. Write $U$ for the union of all retained leaf sets. In particular,
\begin{equation}\label{eq:union}
 |U|\le2hR.
\end{equation}
Here and below $h$ still denotes the original number of centers in this case. Edges of $J$ only certify intersections. No fan has yet rotated.

\subsection{The Wedge Case}\label{sec:wedgeinput}

In the remaining case, a dyadic class of $h$ centers is responsible for $a_0\ge\lambda/O(\ell)$ uncolored edges, between $b$ and $2b-1$ per center, where $b\ge g^4$ is a power of two. A \emph{wedge} $xwy$ consists of two uncolored edges $xw,yw$ designated to $x,y$, respectively. We build an edge-disjoint collection of wedges, allowing different wedges to have the same middle vertex. We keep each wedge in place as soon as it is formed. Our graph $J$ in case \caseW\ has one edge $xy$ per wedge, with its own identifier. We aim for
\begin{equation}\label{eq:wedgeprep}
 |E(J)|\ge a_0/16,\qquad
 \Delta(J)\le2b,\qquad
 \text{multiplicity of any pair}\le t=b/g .
\end{equation}
The last condition ensures that a center with many wedges has many different partners. In particular, $b/16$ wedges imply at least $g/16$ distinct partners.

\begin{lemma}[Disjoint choices]\label{lem:choices}
At a center with $p$ available uncolored edges, one can construct at least $p/3$ choices, with disjoint leaf sets and total size at most $q$. Each choice gives a direct augmentation, a pair of fans whose terminal leaves miss the same color, or a closed fan after an initial rotation. Direct choices have distinct final colors at the center. The construction uses $\wtO(q)$ work and polylogarithmic depth.
\end{lemma}
The construction pairs two paths of leaves just before they first use the same spoke. At most one path continues through that spoke. This gives disjoint lists and permits computing all pairs in parallel from subtree parities. See \cref{sec:choices-proof} for the proof and \cref{fig:tokens} for an example.

\para{Constructing the Wedges}
While fewer than $a_0/16$ wedges have been formed, at most $a_0/8$ uncolored edges are reserved. Centers with at least $b/2$ unreserved edges still account for at least $3a_0/8$ of them. Forbid pairs already joined by at least $t/2$ wedges. This graph has degree at most $4b/t=4g$. Partition it into $O(g)$ independent sets and choose one accounting for $p=\Omega(a_0/g)$ unreserved edges. It has at most $2p/b$ centers.

Apply \cref{lem:choices} to the unreserved edges at these centers. Represent each choice by a single list, concatenating its two leaf lists if it is a pair of fans. Apply \cref{lem:prefix}(i) to these lists. Each leaf occurs in at most $B$ lists by local disjointness. Count a selected pair of lists \emph{once}, irrespective of the original kinds of its two members. Count each selected whole list once according to its original kind. Keep a largest one of the following four classes. It has size at least $p/\Loss$.
\begin{enumerate}
\item \emph{Pairs of lists.} Their centers differ by local disjointness. Group by the unordered pair of centers. Each group has size at most $2b$ and has room for at least $t/2$ new wedges. Truncate each group to its remaining capacity. This retains an $\Omega(1/g)$ fraction. Rotate both sides to the meeting, using only the segment that contains it if the list was concatenated. Its strict prefix is a subset of the selected prefix. At a shared meeting leaf the rotations only remove colors. Reserve the resulting wedges. We add at least $a_0/(g^2\Loss)$ wedges.
\item \emph{Entire direct choices.} Rotate and color simultaneously.
\item \emph{Entire two-fan choices.} Rotate to the two terminals. Choose distinct center marks and activate the resulting $u$-fans as in \cref{sec:operations}.
\item \emph{Entire choices ending in closed fans.} At most $(2p/b)\eta^2$ have more than $q/\eta^2$ internal colors since the total length per center is at most $q$. This is negligible compared with $p/L^C$ for any fixed $C$, since $b\ge g^4$ and $\eta^2L^C=g^{o(1)}$. Discard them and apply the closed-fan operation with distinct missing colors at each center.
\end{enumerate}
The last three cases give the required progress immediately. In particular, the direct choices at one center have distinct colors, and the remaining two cases use separable marks. The first case can occur only $g^2\Loss$ times before \eqref{eq:wedgeprep} holds. No reserved edge enters another fan. We then discard all earlier marks and read the current coloring. When we reach the wedge bound, no augmentation has yet occurred in this construction. Thus each of the original $h$ centers still has at least $b$ uncolored edges. The work and depth of this construction are $M\budget$ and $\budget$.

The target gain is now $h/\budget$ in case \caseF\ and $hb/\budget$ in case \caseW.


\section{Finding Certificates of Augmentation}\label{sec:search}

The input to \alg{Find-Certificates} is the graph $J$ together with the partial coloring and the fan or wedge data from \cref{sec:prepare} (\cref{tab:inputs}). A \emph{certificate} consists of at most four proposed search paths and the edges and marks needed for an augmentation. We show that the algorithm finds many certificates without changing the coloring. We then select a subcollection that admits the parallel recolorings of \cref{sec:local,sec:augment}.

\begin{table}[ht]
\centering\small
\caption{The two inputs to the search. In both cases $h$ counts centers before pruning.}\label{tab:inputs}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
 & \caseF\ (fans) & \caseW\ (wedges)\\
\midrule
An edge $xy$ of $J$ & Two fans with a common leaf & Two uncolored edges $xw,yw$\\
Starting choices & At least $R$ spokes at a longer fan & $b$ missing colors per center\\
Vertex missing $c_0$ & Predecessor of the $c_0$-spoke & Starting center itself\\
Private resources & Centers and all their fan leaves & Individual wedges and marks\\
Target gain & $h/g^{O(1)}$ & $hb/g^{O(1)}$\\
\bottomrule
\end{tabularx}
\end{table}

\Needspace{10\baselineskip}
\subsection{Search Paths}

Choose one missing color $\mu(v)$ at each vertex outside the active centers. In \caseF, mark each center $x$ with one missing color $\alpha_x$. In \caseW, assign no center marks yet. Regard the fan lists and $U$ as empty in \caseW. We use one of two starting rules at $x_0$.
\begin{description}
\item[\caseF.] For every colored spoke of $F_{x_0}$ start a path with that spoke's color $c_0$. Let $u_0$ be its predecessor, so that $u_0$ misses $c_0$.
\item[\caseW.] Start a path for each of $b$ distinct missing colors $c_0$ at $x_0$. Put $u_0=x_0$.
\end{description}
Only starts that pass the degree test below will be used. A path ending at $x_i$ consists of distinct centers $x_0,\ldots,x_i$, with an edge of $J$ specified between consecutive centers. It carries distinct colors $c_0,\ldots,c_i$ and distinct vertices $u_1,\ldots,u_i$ outside the centers and $U$, where
\begin{equation}\label{eq:path}
 \chi(x_k u_k)=c_{k-1},\qquad c_k=\mu(u_k)
 \qquad (1\le k\le i).
\end{equation}
The \emph{source} $u_i$ misses $c_i$. When we extend to a new neighbor $y$ of $x_i$ in $J$, we seek a common missing color at $y$ and $u_i$. If $y$ uses $c_i$ on $yv$, then giving $yv$ a missing color of $v$ would free $c_i$ at $y$. The next request therefore uses $v$ as its source, as in \cref{fig:path}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small]
\node[disc] (x0) at (0,0) {$x_0$};
\node[disc] (x1) at (4.9,0) {$x_1$};
\node[disc] (x2) at (9.8,0) {$x_2$};
\draw[aux] (x0)--node[above=2pt]{$e_1\in E(J)$}(x1);
\draw[aux] (x1)--node[above=2pt]{$e_2\in E(J)$}(x2);
\node[disc] (u) at (4.9,-1.55) {$u_1$};
\draw[edge] (x1)--node[tag,right=1pt]{$c_0$}(u);
\node[below=3pt] at (x0.south) {misses $c_0$};
\node[below=3pt] at (x2.south) {misses $c_1$};
\node[right=4pt] at (u.east) {misses $c_1$};
\draw[move] (4.44,-1.30) to[bend left=42] node[left=1pt,font=\footnotesize,align=right]{recolor $x_1u_1$\\to free $c_0$} (4.44,-.31);
\end{tikzpicture}
\caption{A search in case \caseW. Each dashed arc represents a wedge. Making $x_1$ miss $c_1$ together with $x_2$ lets us use $e_2$. Agreement with $u_1$ instead lets us recolor $x_1u_1$, freeing $c_0$ for $e_1$.}\label{fig:path}
\end{figure}

In \caseW, a positive answer for $i=0$ gives a $u$-fan using the specified wedge. In \caseF, the color $c_0$ is present at $x_0$. If $y$ misses $c_0$, then $y$ and the predecessor $u_0$ are different witnesses, so \cref{lem:witness} applies. When two paths meet at their first step we will use the same distinction.

In case \caseF\ we maintain two additional invariants along each path.
\begin{enumerate}
\item The center marks on the path are distinct and avoid all its fan colors and all the $c_k$.
\item For $k\ge1$, $c_k$ is absent from the fans through $x_k$ and from the next fan $F_{x_{k+1}}$ if present. Also $c_0$ is absent from $F_{x_1}$ if present.
\end{enumerate}
The second condition is asymmetric in time. On a path through $x_3$ we allow $c_1$ on $F_{x_3}$, but require it to be absent from $F_{x_0},F_{x_1},F_{x_2}$. When the backward pass needs $c_1$, it has already dropped $F_{x_3}$.

\subsection{Extending the Search Paths}

Let $e=|E(J)|$. Starting with the available centers $X_d$, define $X_{j-1}$ for $j=d,\ldots,1$ by retaining the centers of $X_j$ with at least $e/(4dh)$ incident edges into $X_j$, counting multiplicity. At most $e/(4d)$ edges are lost per step, since there are at most $h$ vertices to remove. Thus $J[X_0]$ contains at least $3e/4$ edges.

In \caseF\ start at all the longer-class endpoints in $X_0$. There are at least $3e/(4g)$ of them. In \caseW\ start at all vertices in $X_0$, at least $3e/(4b)$ since $\Delta(J)\le2b$. Write $N_i$ for the number of paths retained at level $i$ and set
\begin{equation}\label{eq:scaleS}
 Z=\begin{cases}hR&\text{in \caseF},\\ hb&\text{in \caseW}.\end{cases}
 \qquad N_0\ge Z/\Loss .
\end{equation}

At step $j$, extend paths ending at $x=x_{j-1}$ toward $X_j$, always omitting centers already on the path. In \caseF\ use every such neighbor. In \caseW\ use the following deterministic rule. At $x$, sort the eligible edge identifiers into $X_j$ by the opposite endpoint, \emph{before} omitting visited centers. Distribute this sequence cyclically among $t=b/g$ groups. Since equal neighbors are consecutive and have multiplicity at most $t$, each group has distinct neighbors. Each group contains between $\lfloor g/(64d)\rfloor$ and $2g$ identifiers. Distribute the paths ending at $x$ cyclically among these same groups. Extend each path along the edges in its group, omitting the at most $d$ visited centers. In either case the number $A_j$ of proposed extensions satisfies
\begin{equation}\label{eq:branch}
 N_{j-1}g/\Loss\ \le\ A_j\ \le\ 2gN_{j-1}.
\end{equation}

\subsection{The Algorithm \alg{Find-Certificates}}\label{sec:level}

\begin{steps}{\alg{Find-Certificates}$(J)$}
\item Prune $J$ to obtain the nested sets $X_0\subseteq\cdots\subseteq X_d$. Start paths at $X_0$ as in \cref{tab:inputs}.
\item For $j=1,\ldots,d$, propose neighbors in $X_j$. Apply the five tests below to the $A_j$ proposals. Keep at most one continuing path per vertex--color pair.
\item If certificates account for at least $A_j/(16B)$ proposals, return these certificates. Otherwise discard the certificates and proceed with the continuing paths.
\end{steps}

At level $j$ write $A=A_j$. The path ends at $x=x_{j-1}$ with color $c=c_{j-1}$ and source $u=u_{j-1}$. A proposal to $y=x_j$ has \emph{key} $(y,c)$ and source $u$. Apply the following five tests in order. Each proposal contributes at most once to the stopping count. When a group yields a certificate, remove the whole group and add its size to the count. A pair in Test~2 contributes two. A group of $B+12$ in Test~4 contributes $B+12$, although its certificate uses at most four paths. \Cref{tab:cases} gives the corresponding recolorings.

\subpara{Test 1 (Fan conflicts)}
This step is only for \caseF. If two center marks agree, or a center mark occurs on another fan, record a two-witness certificate. Otherwise, if $\alpha_y$ equals an earlier path color, group such proposals from the same old path by this mark. Each pair gives two centers with the same mark joined through $x$. Discard at most $d$ unpaired proposals per old path.

If $F_y$ has a $c$-spoke, compare its predecessor with $u$. Equality costs at most $B$ proposals per old path since $u$ has at most $B$ neighboring centers. Discard these. For distinct vertices, at $j=1$ we have two different fan witnesses. At $j>1$ the new spoke is the only $c$-spoke on the path, so record a single path ending with this spoke and the mark $(u,c)$.

\subpara{Test 2 (Proposals with the same key)}
For each key, pair proposals with different sources until no such pair remains. Each pair gives a certificate consisting of two paths ending at $y$. To find a maximal pairing in parallel, match a strict majority class against all other items if it exists. Otherwise sort by source and pair opposite halves, setting the last item aside if the size is odd. No source class in the paired sequence exceeds half its size, so the two members of each pair have distinct sources.

\begin{claim}\label{cl:key}
After removing the pairs, each key has at most $B$ proposals.
\end{claim}
\begin{proof}
The remaining proposals have a common source $u$. At the first step in \caseW\ it specifies the starting center. At the first step in \caseF\ it is adjacent to at most $B$ starting centers. Each center started at most one path with color $c$. At later steps $u$ is adjacent to at most $B$ possible preceding centers $x$. For fixed $x,u$, the edge $xu$ determines the preceding key $(x,\chi(xu))$. We kept just one path per preceding key, and this path proposes to $y$ at most once.
\end{proof}

Keep one proposal per remaining key. If $y$ misses $c$, record a single-path certificate with terminal mark $(y,c)$. Otherwise let $yv$ be the unique $c$-edge at $y$. This edge is outside $F_y$. The vertex $v$ is not an active center by independence.

\subpara{Test 3 (Repeated vertices and fan leaves)}
Discard a proposal if $v$ already occurs as an auxiliary vertex on its path. For a fixed old path, the $c$-edges at the distinct new centers form a matching, so this costs at most $d$ proposals. Also discard every proposal with $v\in U$. The total cost of the latter over the entire level is at most
\begin{equation}\label{eq:charge}
 \#\{(y,c)\mid \chi(yv)=c\text{ for some }v\in U\}
 \ \le\ \sum_{v\in U}|N_H(v)\cap X|
 \ \le\ B|U| .
\end{equation}
Here $X$ is the original independent set. Before Test~2 many paths could charge the same edge $yv$. Now each surviving key identifies a different physical edge because $X$ is independent. Thus \eqref{eq:charge} bounds the loss over the entire level even if one particular path loses all its proposals.

\subpara{Test 4 (Repeated missing colors)}
Let $a=\mu(v)$. Since $\chi(yv)=c$, we have $a\ne c$. Group the proposals of each old path by $a$. For each full group of $B+12$ proposals with the same $a$, record a certificate of the form in \cref{lem:equal}. It uses at most four extensions. Among the remaining proposals, discard those with $a$ one of the old path colors or old center marks. There are only $O((d+1)B)$ such proposals per old path.

In \caseW\ extend every remaining proposal by setting $u_j=v,c_j=a$, even if $y$ also misses $a$. This way the only single-path terminal marks are the $(y,c)$ retained in Test~2. Multiple incoming colors at $y$ might otherwise claim the same $(y,a)$.

In \caseF, if $y$ misses $a$, we can recolor $yv$ to free $c$. Record this as a single-path certificate. For the rest, one check remains.

\subpara{Test 5 (Occurrences of the new color on a fan)}
If $a$ occurs with different predecessors, use \cref{lem:witness}. If $a$ occurs only in $F_y$, record a single path with this spoke and the mark $(v,a)$. If it occurs nowhere, extend with $u_j=v,c_j=a$. The new mark is different from $\alpha_y$ since $y$ does not miss $a$, and all invariants hold.

Otherwise $a$ occurs in an old fan. Assign the proposal to the last such center $z$ along its path. For each fixed old path and $z$, pair proposals with different $a$'s maximally. Each pair gives a certificate of the form in \cref{lem:old}. The remaining proposals have the same $a$, hence at most $B+11$ per $z$. Discard these. This costs $O((d+1)B)$ per old path.

\subsection{Analysis of \alg{Find-Certificates}}\label{sec:growth}

Count the proposals represented by certificates, counting each proposal once. If the count is at least $A/(16B)$, stop. Each certificate represents at most $B+12$ proposals, so there are $\Omega(A/B^2)$ certificates. Otherwise continue.

\begin{lemma}\label{lem:growth}
At some level $j\le d$ there are at least $Zg^j/L^{O(j+1)}$ certificates. At most $2hqg$ proposals are materialized in any one level.
\end{lemma}
\begin{proof}
Suppose $N_{j-1}\ge N_0$. Apart from compression of equal keys, the explicit discards total
\[
 O((d+1)B N_{j-1}+B|U|)=o(A/B).
\]
Indeed, $|U|\le2Z$ by \eqref{eq:union} in \caseF, and $U$ is empty in \caseW. Use \eqref{eq:scaleS}, \eqref{eq:branch}, and $\Loss=g^{o(1)}$. By \cref{cl:key} compression loses at most a factor $B$. Even if we subtract every other loss \emph{after} this compression, a continuing level satisfies
\begin{equation}\label{eq:growing}
 N_j\ge A/B-A/(16B)-o(A/B)\ge A/(2B)\ge N_{j-1}g/\Loss .
\end{equation}
This proves $N_j\ge N_{j-1}$, closing the induction. Continuing through all $d$ levels would yield at least $Zg^d/L^{O(d+1)}>hq$ paths, since $Z\ge h$, $q\le n$, and $g^d\ge(n+2)^2$. Only $hq$ keys exist. Thus the search stops, and \eqref{eq:growing} up to the stopping level proves the first assertion. The second follows from the key bound, $N_0\le hq$, and the right side of \eqref{eq:branch}.
\end{proof}

\subsection{Selecting Compatible Certificates}\label{sec:pack}

For each certificate retain only the paths used by the corresponding recoloring. We bound the number of certificates that conflict with a fixed one. The choice of what constitutes a conflict differs in the two cases.

\para{The Fan Case}
Forbid reuse of a center, a pair of centers adjacent in $K$, or an auxiliary vertex $v$ outside $U$ between different certificates. These rules make the supports disjoint. Fix a center at position $i$ on a path of $j$ steps. There are at most $g^i$ possible sequences before it and $g^{j-i}$ after it, since $J$ is simple and has maximum degree $g$. The starting color has at most $2R$ possibilities and then \eqref{eq:path} determines everything. Each extension contributes to only one certificate. Thus a center occurs in at most $2R(j+1)g^j$ certificates. An auxiliary vertex is adjacent to at most $B$ centers. The conflict degree is bounded by
\[
 O((j+1)^2(1+B+\Delta(K))R g^j)\le Rg^{j+1}\Loss .
\]
Sampling with probability inversely proportional to the conflict degree and discarding conflicting samples (\cref{sec:conflict-sampling}) retains at least
\begin{equation}\label{eq:cancel}
 \frac{hR g^j}{L^{O(j+1)}}\cdot\frac{1}{R g^{j+1}\Loss}
 \ =\ \frac{h}{g L^{O(j+1)}}
\end{equation}
certificates. The $R$ choices of starting spoke offset the factor $R$ in the conflict degree, as anticipated in \cref{sec:overview-count}.

\para{The Wedge Case}
Here we allow common centers. Forbid reuse of a wedge identifier, an auxiliary vertex, a starting mark, or a single path's terminal mark. Starting and terminal marks use one common vertex--color index. Repetition within one certificate counts only once.

To bound the use of an identifier, put $H_j=(8g)^j$. Inductively, at level $j-1$ each identifier occurs on at most $H_{j-1}$ paths, and at most $2bH_{j-1}$ paths end at a given center. The latter follows by summing over incident identifiers, and holds initially since each center starts at most $b$ paths. Old occurrences multiply by at most $2g$. For new occurrences, an identifier lies in only one group at each endpoint. The cyclic assignment gives at most
\[
 2\lceil 2bH_{j-1}/t\rceil\le4gH_{j-1}+2
\]
new occurrences. The two contributions sum to at most $H_j$. This proves both bounds without any independence assumption.

Each starting mark has load at most $(2g)^j$ and a terminal mark is added at most once after compression. An auxiliary vertex is added at most $B$ times per level by \eqref{eq:charge} applied to this singleton. Its cumulative load is at most $B\sum_{i=0}^{j-1}(2g)^i$. Thus the conflict degree is $O((j+1)(H_j+(2g)^j+2B(2g)^{j-1}+1))$. Dividing the certificate bound of \cref{lem:growth} by one plus the conflict degree leaves at least $hb/L^{O(j+1)}$, since $8^j\le L^{O(1)}$. The directed selection rule retains this many certificates up to a constant. Forbidding shared centers here would lose a factor of order $b$.

\para{Implementation}
Index fan positions by leaf and by color at each center. All memberships and comparisons in one proposal use $\poly(d,B,\ell)$ work, including the bounded groups in Test~4. The graph $K$ and the list of meetings can be built from $O(Bhq)$ incidences. Test sampled conflicts by aggregation on the listed resources, and in \caseF\ also across edges of $K$. Store a fan by reference until its certificate is selected. In particular, neither the conflict graph nor all walks of length $d$ are enumerated. The total cost is $M\budget$ work and $\budget$ depth by $hq=O(M\ell)$ and \cref{lem:growth}.

\addtocontents{toc}{\protect\continuecontents}
\section{Parallel Recoloring Lemmas}\label{sec:local}

The search uses two sources of a missing color. A center may miss the color itself, or the predecessor of a spoke of that color may miss it. We prove in \cref{lem:witness} that two distinct sources in a connected family of fans suffice for an augmentation. We first state the two parallel recoloring lemmas used in the proof and defer their proofs to \cref{sec:batch}.

\subsection{Preserving Fan Rotations}

A fan is \emph{available} if its first spoke is uncolored, the other spokes have their specified colors, and each predecessor misses the next spoke's color. Availability suffices to rotate the fan individually. Simultaneous rotations also require the disjointness conditions in \cref{sec:cross-star}.

Each \emph{instance} consists of $O(d+1)$ fans at distinct independent centers and $O(d+1)$ additional vertices. Its support comprises its centers, leaves, and additional vertices. Distinct instances have disjoint supports, with two exceptions.
\begin{itemize}
\item In an instance consisting solely of marks, we require separability across instances. Vertices may be shared.
\item For a batch of closed fans we allow a shared center, with distinct missing colors assigned there. All leaves are private and centers are independent.
\end{itemize}
In all cases the total size of the fan lists is $O(M)$. If two proposed search paths use the same fan within one instance, we retain it once.

Fix disjoint subpalettes $A,B'$ of $[q]$, each of size at least $q/(C(d+1))$ for a fixed constant $C$. A marked instance has color type $\{\alpha,\beta\}$, with $(\alpha,\beta)\in A\times B'$. The two subpalettes determine the order uniquely. We specify a mark $(p,\alpha)$ and at most five marks of color $\beta$. No fan uses $\alpha$. Usually no fan uses $\beta$ either. We allow the following exception. One or two spokes of color $\beta$ may be \emph{designated}. For a designated spoke $xU$ with predecessor $V$, include $(V,\beta)$ among the marks. We require $p$ to be the center of the first designated spoke. In the two-spoke case both are first colored spokes of their fans and the four leaves are distinct. Any additional $\beta$-marks are at distinct vertices away from the designated positions and $p$.

The \emph{internal colors} are the spoke colors other than the designated color. A change of $\alpha$ must preserve the mark at $p$ with its new color. A change of $\beta$ must act on all its marks and designated spokes together. By \eqref{eq:cutoff}, $O(d+1)$ short fans have fewer than $q/\eta^2$ internal colors. The same bound suffices for a single longer closed fan.

\begin{lemma}[Batching by type]\label{lem:batch}
Given $f$ marked instances as above, each with at most $q/\eta^2$ internal colors, we can retain at least $f/\fast$ of them with compatible types. In each retained instance, the following hold for some $\alpha'\in A,\beta'\in B'$.
\begin{enumerate}
\item The specified marks have colors $\alpha'$ and $\beta'$, respectively. Separable marks remain separable.
\item All the fans are available in their original order, with the designated spokes recolored to $\beta'$ and all internal colors unchanged. Neither $\alpha'$ nor $\beta'$ is an internal color.
\end{enumerate}
Only colors in $A\cup B'$ are used for flips. Each participating fan still accounts for one uncolored edge at its center, even when the instance is discarded. Other uncolored edges stay in place. The work and depth are $(M+q+f)\fast$ and $\fast$, respectively.
\end{lemma}

Only rotations can move a color outside $A\cup B'$. Reversing those rotations on retained instances restores the reserved marks. Edges outside the fans with colors outside $A\cup B'$ are unchanged.

\Needspace{15\baselineskip}
\para{Interference Between Flips and Rotations}
Equal types share a single decision on each alternating component. Flips for disjoint types commute. In either case a flip can invalidate a subsequent rotation.

\begin{example}\label{ex:cross}
Consider \cref{fig:damage} with five available colors. Flipping $x,A,B,y,E$ allows us to color $xp$ with $1$. Independently, we could flip $y,C$, rotate the fan $(y;r,B)$ and color $yB$ with $3$. But the first flip changes $yB$ to $2$. Moving $2$ to $yr$ conflicts with $rT$, and assigning the old color $1$ to $yr$ conflicts with $yE$. We must protect the color on $yB$ and its absence at $r$.
\end{example}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \v/\i in {p/0,x/1,A/2,B/3,y/4,E/5,F/6}{\coordinate (\v) at (1.92*\i,0);}
\coordinate (r) at (7.68,-1.45); \coordinate (T) at (9.60,-1.45);
\coordinate (C) at (5.76,-1.45);
\draw[gap] (p)--(x) (y)--(r);
\foreach \u/\v/\c in {x/A/1,A/B/2,B/y/1,y/E/2}
  \draw[edge] (\u)--node[tag,text=blueedge]{$\c$}(\v);
\draw[edge,orangeedge] (y)--node[tag]{$3$}(C);
\draw[edge,draw=grayed] (E)--node[tag]{$4$}(F) (r)--node[tag]{$2$}(T);
\foreach \v in {p,x,A,B,y,E,F}{\node[vertex] at (\v){}; \node[above=1pt] at (\v){$\v$};}
\foreach \v in {C,r,T}{\node[vertex] at (\v){}; \node[below=2pt] at (\v){$\v$};}
\draw[move] (6.66,.16) .. controls (6.95,1.03) and (8.84,.89) .. (7.83,-.45);
\node[anchor=west,font=\footnotesize,text=orangeedge] at (8.02,-.74) {move $1$ to $yr$};
\end{tikzpicture}
\caption{The $\{1,2\}$-path $x,A,B,y,E$ intersects the fan $(y;r,B)$ in its colored spoke $yB$. The $\{3,4\}$-path $y,C$ is edge-disjoint from the first path. Flipping both paths would invalidate the intended rotation at $y$.}\label{fig:damage}
\end{figure}

For instances on disjoint supports, independently keep each instance in place with probability $3/4$, rotate one uniformly chosen fan fully with probability $1/8$, and use the remaining probability $1/8$ for a specified partial rotation or for staying in place. For an instance consisting solely of marks, make no rotation. A \emph{proposal} specifies one component of the instance's type to flip, or no flip. We may protect the following data from other proposals.
\begin{itemize}
\item In the original position, all fan edges and the missing colors required for their rotations.
\item In any position, a constant number of marks of the two working colors. Across proposals these marks must be separable.
\end{itemize}
An edge or mark in a reserved color outside the working parts is safe from flips. Uncolored edges do not participate in flips. A proposal after a partial rotation that finishes the augmentation needs only its endpoint marks.

\Needspace{7\baselineskip}
\begin{lemma}[Simultaneous flips]\label{lem:last}
Suppose the types are compatible. Given the positions of all other instances, suppose each instance makes a proposal with probability at least an absolute constant. We can select $\Omega(f/\ell^4)$ proposals such that no selected flip changes the protected data of another selected proposal. Given proposals computable by a constant number of component lookups per instance, the work and depth are $(M+q+f)\polylog n$ and $\polylog n$.
\end{lemma}

We execute each selected flip once and leave unselected instances in their current positions. In each application we check the legality of an instance's own changes and the compatibility of the final assignments.

For closed fans with private leaves we complete all rotations first and use the fair component flips of \cref{lem:closed-batch}. The distribution on temporary positions in \cref{lem:last} serves a different purpose. It limits how many other fans a prescribed path can damage when rotations are still to come.

\subsection{Basic Recoloring Operations}\label{sec:operations}

We describe one instance of each operation. We first assign disjoint subpalettes to the color roles (\cref{sec:palette}). A reserved part is never flipped until its first use. Temporary rotations in its colors are undone on retained instances. We apply \cref{lem:batch} and reuse $\alpha,\beta$ for the resulting colors. We then apply \cref{lem:last} as needed. Whenever the next operation depends on one of constantly many outcomes, keep a largest class. Since $(\fast)^{O(d+1)}\le\Loss$, these $O(d+1)$ steps together lose a factor $\Loss$ and take $(M+q+f)\Loss$ work and $\Loss$ depth.

\para{Three Marked Vertices}
Given $(p,\alpha),(u,\beta),(v,\beta)$, with no designated spoke, make $p$ and one of $u,v$ miss the same color. For separable marks use the independent component flips in \cref{lem:three}, preserving separability. The common color may come from either subpalette. For disjoint supports, propose to flip just the component of $p$ in the original position. The common color is then in $B'$ and all fans remain available. We can in particular activate a separable collection of $u$-fans. If only the two leaf marks have been specified and the sets of centers and leaves are disjoint, assign center colors as follows. A center serving $k$ pairs is incident to at least $2k$ uncolored edges. Give each pair two private missing colors at the center and choose one different from its common leaf color. This produces a separable collection of $u$-fans. If marks were already specified and some triples agree, separate these direct augmentations first and take the larger class.

\para{One Designated Spoke}
Suppose $xU$ is the only $\beta$-spoke, with predecessor $V$, and $x$ misses $\alpha$. Let $u\ne x,V$ miss $\beta$. Use the marked instance with $p=x$ and $\beta$-marks at $V,u$. In the original position flip the component of $x$. There are two possibilities.
\begin{enumerate}
\item If it avoids $V$, rotate to $V$ and color $xV$ with $\beta$. The prefix ending at $V$ uses neither working color.
\item If it contains $V$, the two endpoints of the path are $x,V$. It avoids $u$. Now $x$ and $u$ miss $\beta$, the edge $xU$ has color $\alpha$, and $V$ misses $\alpha$. The fan remains available with this one change of color.
\end{enumerate}
For the closed fan in \eqref{eq:closed}, mark $x$ with $\alpha$ and $y,u_t$ with $\beta$, and designate $xu_0$. After batching, \cref{lem:closed-batch,sec:trials} give a constant fraction of successful augmentations, even with shared centers.

\para{Two Designated Spokes}
Suppose the first colored spokes $xU_x,zU_z$ both have color $\beta$ and their predecessors $V_x,V_z$ are the current uncolored leaves. The four leaves are distinct. No other spoke uses $\beta$, and $x$ misses $\alpha$. After batching we can either augment at $x$ or make $x$ miss $\beta$ while preserving both fans, changing only the first colored spoke at $x$ to $\alpha$.

To see this, fix the positions of the other instances. Temporarily delete $zU_z$ in the two-color graph. If $x$ is connected to $V_x$, that path has both endpoints specified. It avoids $z,U_z,V_z$, which all miss $\beta$ after the deletion. In the original position, flipping the path gives the claimed change. Otherwise, putting the $\beta$-edge back at $zU_z$ or $zV_z$ can join the components of $x,V_x$ in at most one way. Indeed, $z$ would have to be the other endpoint of one path, and only one of $U_z,V_z$ could be the other endpoint of the second path. A position that leaves them separate permits an immediate augmentation at $x$.

In \cref{lem:last} give the original position probability $3/4$, the rotation of just the first spoke at $z$ probability $1/8$, and distribute the remaining $1/8$ uniformly over single full rotations. In either of the first two positions accept a direct augmentation when $x,V_x$ are separate. In the original position also accept the change of spoke if the path joins $x$ to $V_x$ and avoids $zU_z$. These tests use one common computation of components. The deletion was only for the proof.

\subsection{The Two-Witness Lemma}\label{sec:witness}

For a fan $F_x$ at $x$, a color $\gamma$ has a \emph{witness} at $x$ in either of two cases. If $x$ misses $\gamma$, the witness is $x$. If $F_x$ has a $\gamma$-spoke, the witness is its predecessor. In both cases the witness is a vertex missing $\gamma$. A repeated name for the same missing color at the same leaf still gives only one witness.

\Needspace{7\baselineskip}
\begin{lemma}[Two witnesses]\label{lem:witness}
Consider a connected family of $O(d+1)$ short fans at distinct independent centers, where two fans are adjacent if they have a common leaf. Suppose some color has different witnesses at two different centers. Then the family admits an augmentation. For $f$ such families on disjoint supports we obtain $f/\Loss$ augmentations in $(M+q+f)\Loss$ work and $\Loss$ depth.
\end{lemma}
\begin{proof}
Mark each center with a missing color, including the specified color at an endpoint if the witness is that center. We work in the intersection graph on these fans. In this proof, distances and shortest paths refer to this graph. We have a conflict if a center's mark equals another center's mark or a color on another fan.

\subpara{Case 1. A center is a witness}
If there is any conflict, choose a closest conflicting pair in the intersection graph. Take a shortest path $x_0,\ldots,x_k$ between them, with $x_0$ missing the conflicting color $\gamma$. Each internal mark avoids all fans and other marks on the path, and no internal fan uses $\gamma$, by minimality. The path has no chord.

Rotate $F_{x_0}$ to its first leaf in $F_{x_1}$ and retain only this leaf. Before the meeting, no other retained fan is touched. At the meeting only a color can be removed. Now $x_0$ still misses $\gamma$. If $x_k$ uses $\gamma$ on its fan, apply the one-spoke operation there with $u=x_0$. The mark at $x_k$ avoids all remaining fans by minimality, since the old fan at $x_0$ has been dropped. Unless we augment, the endpoints now miss a common color which no remaining fan uses.

For $k>1$ use the three-vertex operation at $x_1$ with $x_0,x_k$ as the other two vertices. Either $x_0,x_1$ now miss a common color or $x_1,x_k$ do. In the latter case drop $x_0$ and repeat on the shorter path. Reserve separate parts for the successive center marks and one part for the common color, which stays in its own part. When adjacent centers miss a common color, rotate both to a common leaf minimizing the sum of positions, as in \cref{sec:overview-rec}. Activate the resulting $u$-fan centered at that leaf.

\subpara{Case 2. Both witnesses are leaves}
We can assume there is no conflict. Hence we may reserve separate parts for all the center marks and the specified color before doing any flips. For the specified color $\gamma$, choose a closest pair $x,z$ with different predecessors $V_x,V_z$ and retain a shortest path between them. No internal fan uses $\gamma$, since its predecessor would differ from at least one of $V_x,V_z$. The two $\gamma$-spokes end at distinct leaves by properness. Neither leaf can be either predecessor, since the predecessors miss $\gamma$. Thus the four leaves are distinct.

If the prefix of $F_x$ through $V_x$ meets the next fan, truncate $F_x$ at $V_x$. This preserves the connection. Apply the one-spoke operation at $z$ with $u=V_x$. Unless we augment, $z,V_x$ miss a common color outside all fan colors. Apply the three-vertex operation at $x$ with these two vertices. Agreement with $V_x$ permits rotation to $V_x$ and direct coloring. Agreement with $z$ reduces to the preceding case. The same argument applies with $x,z$ interchanged.

Otherwise the two prefixes through $V_x,V_z$ avoid all other fans on the path. Rotate to both predecessors, keeping the suffixes. The path is still connected. Apply the two-spoke operation. Unless we augment, $x$ now misses the color of the first spoke at $z$, reducing again to the center case. We can choose fresh center marks at this reduction, since there are no further obligations outside the family. There are $O(d+1)$ operations in all. To find the paths, group equal leaves within a family and compute distances on its $O(d+1)$ centers. This costs only a factor polynomial in $d$ and $\ell$ over the total size of the lists.
\end{proof}

\Needspace{10\baselineskip}
\section{The Algorithm \alg{Extend-Coloring} (Proof of Theorem~\ref{thm:ext})}\label{sec:augment}
\sectionmark{Extending the Coloring}

We complete Step~5 of \alg{Extend-Coloring}. Sort the certificates selected in \cref{sec:pack} by their stopping test and the applicable row of \cref{tab:cases}. Retain a largest class. Each certificate either yields an immediate augmentation or allows us to propagate a missing color back along a path. Discarding a certificate at any subsequent selection preserves the augmentations already performed.

\begin{table}[!htb]
\centering\small
\caption{From the five search tests of \cref{sec:level} to the recoloring operations.}\label{tab:cases}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}c>{\raggedright\arraybackslash}Xl@{}}
\toprule
Test & Reason for stopping & Recoloring argument\\
\midrule
1, 5 & A color has two distinct fan witnesses & \Cref{lem:witness}\\
1, 2, 4, 5 & One path ends at a missing color or a usable spoke & \Cref{sec:back}, one path\\
2 & Two paths reach the same $(y,c)$ from distinct sources & \Cref{sec:back}, two paths\\
4 & Many neighbors give the same new color & \Cref{lem:equal}\\
5 & Two different new colors occur on the same earlier fan & \Cref{lem:old}\\
\bottomrule
\end{tabularx}
\end{table}

\Needspace{12\baselineskip}
\subsection{Assigning Missing Colors}\label{sec:reserve}

In \caseF\ we have disjoint supports. In \caseW\ one center can occur in many certificates. We use the following rule whenever an operation requires a fresh missing color at such a center.

\begin{lemma}\label{lem:supply}
In \caseW, suppose each certificate needs $O(d+1)$ color roles. Some roles have specified colors, consistent within each certificate, and any prescribed marks are already separable. Each remaining role needs fresh missing colors at participating centers, with at most one request per center, role, and certificate. We can retain a $(C(d+1))^{-O(d+1)}$ fraction of the certificates and meet the requirements in disjoint subpalettes of size $\Omega(q/(d+1))$, assigning distinct marks to distinct certificates.
\end{lemma}
The key point is that a center belongs to at most $2b$ selected certificates and misses at least $b$ colors. Sampling a suitable fraction of the certificates leaves enough distinct missing colors in each part of the palette. \Cref{sec:supply-proof} gives the calculation.

For two paths with a common last color we defer part of this partition until we know which path to keep. Use half the palette for all earlier specified colors, allowing repetitions between the two paths. Divide the remaining half among the last color and the required center marks. For \caseF\ include the earlier center marks in the first half. Once a single path is chosen, split the first half by index for that path. All final parts still have size $\Omega(q/(d+1))$. The later subdivision is independent of all earlier choices and costs another $(C(d+1))^{-O(d+1)}$ factor. In \caseW\ the center marks reserved in the other half are untouched.

\subsection{Augmentations from One or Two Search Paths}\label{sec:back}

Consider a path entering $x_j=y$ with color $c=c_{j-1}$ and source $u=u_{j-1}$. Our first objective for $j>1$ is to make $y,u$ miss the same color, while reserving the earlier colors on the path. We set aside the required parts before the first flip. The search invariants ensure that the colors of different roles on one path are distinct. We reserve only the marks we will use. For instance, a direct replacement on $yv$ needs no mark at $y$.

\subpara{One path}
If $y$ misses $c$, the objective is already met. There are three other ways a single path could have ended, all in \caseF.
\begin{itemize}
\item If $F_y$ has a $c$-spoke and $j>1$, no earlier fan uses $c$. Apply the one-spoke operation at $y$ with the extra mark $(u,c)$. Unless we augment, $y,u$ miss a common color in the part for $c$, and the spoke has moved to the part for $\alpha_y$.
\item If $\chi(yv)=c$ and $a=\mu(v)$ is missing at $y$, replace $c$ by $a$ on $yv$.
\item If $a$ occurs only in $F_y$, first apply the one-spoke operation at $y$ with extra mark $(v,a)$. Unless we augment, the operation gives $y,v$ a common missing color, which we use on $yv$ in place of $c$.
\end{itemize}
In the last two cases $v$ is outside all the fan lists and the replacement frees $c$ at $y$. In the third case the operations on $a,\alpha_y$ avoid the part of $c$. Thus the replacement works even at $j=1$, when $c_0$ still colors a spoke of $F_{x_0}$.

\subpara{Two paths}
If $j=1$ in \caseF, the two sources are different predecessors of $c_0$-spokes on two fans joined through $y$, so \cref{lem:witness} applies. Otherwise apply the three-vertex operation at $y$ with the two sources as the other vertices. In \caseF\ the incoming color is outside all the fans of both paths, and the mark at $y$ has passed the checks on both. In \caseW\ the sources are distinct starting centers for $j=1$ and distinct auxiliary vertices otherwise. Marks are separable by \cref{sec:pack,sec:reserve}. Choose the path whose source now agrees with $y$ and discard the other path. The common color is in the union of the two parts just used.

\para{The Backward Pass}
For $i=j-1,j-2,\ldots,1$ maintain the following invariant. The vertices $x_{i+1},u_i$ miss a common color. The edge $x_i u_i$ still has color $c_{i-1}$, and $u_{i-1}$ still misses $c_{i-1}$. In \caseF\ retain the fans through $x_{i+1}$. The common color occurs on none of these fans. Initially this follows either from the search invariant for $c_i$ or from the operation that creates the common color. Apply the three-vertex operation to $x_i,x_{i+1},u_i$ using the reserved mark at $x_i$.
\begin{enumerate}
\item If $x_i,x_{i+1}$ agree, use their meeting. In \caseF\ rotate to a minimum-sum common leaf. In \caseW\ use their particular wedge identifier. Activate the resulting $u$-fan.
\item If $x_i,u_i$ agree on $\gamma$, make the replacement
\begin{equation}\label{eq:replace}
             \chi(x_i u_i)\ \gets\ \gamma
             \qquad\text{freeing } c_{i-1}\text{ at }x_i.
\end{equation}
The part for $c_{i-1}$ was reserved, so the mark at $u_{i-1}$ survives. Drop $x_{i+1}$. For $i>1$ the search invariant excludes $c_{i-1}$ from the remaining fans. Thus the invariant holds for the next iteration.
\end{enumerate}

At $i=1$, or directly if $j=1$, the last agreement in \caseW\ is at $x_0,x_1$ and gives an actual wedge to activate. In \caseF, $x_1$ misses $c_0$ while the original $c_0$-spoke and its predecessor at $x_0$ are still available. Apply \cref{lem:witness}. The case $j=1$ in which $F_y$ itself had a $c_0$-spoke was already settled by two witnesses in the search.

It remains to verify that the replacements can be performed simultaneously in \caseW. Distinct selected paths use distinct auxiliary vertices and hence distinct edges in \eqref{eq:replace}. At a common center the new colors are distinct by separability. The colors released there are also distinct, since the old edges formed part of a proper coloring. When $i=1$, a released mark cannot equal another selected path's starting mark at that vertex. Just before replacement the same vertex would have used and missed that reserved color. For $i>1$ the corresponding marks are at private auxiliary vertices. This proves separability inductively. At the final wedge activations, middle vertices may coincide, even with earlier auxiliary vertices. All earlier obligations have ended. The wedges use distinct edges and provide two uncolored edges per requested middle-vertex mark.

\subsection{Augmentations from Several Extensions of a Path}

Tests~4 and~5 can also stop the search on a group of extensions of one path. We show that each such group gives an augmentation within the indicated family, so the backward pass is unnecessary.

\begin{lemma}[Equal new colors]\label{lem:equal}
Suppose the last center $x$ proposes color $c$ to $B+12$ different neighbors $y$. The edges $yv_y$ have color $c$, the vertices $v_y$ are outside $U$ and the centers, and all $v_y$ miss the same color $a$. In \caseF\ none of the fans $F_y$ uses $c$. At most four of the proposed extensions suffice for an augmentation, with the batch guarantees of \cref{sec:local}.
\end{lemma}
\begin{proof}
We first reduce to four neighbors with a connection through $x$ and no use of $a,c$ on any retained fan. For \caseW\ take any four. In \caseF, if more than $B$ of the $F_y$ use $a$, two have different predecessors because any one leaf is adjacent to at most $B$ centers. These two and $x$ suffice by \cref{lem:witness}. Otherwise at least twelve of the $F_y$ avoid $a$. Truncate each at its first leaf in $F_x$. On $F_x$ cut the ordered list immediately before the leaf of each $a$- or $c$-spoke, if present. There are at most three intervals. Four of the twelve meetings are in one interval. Rotate $F_x$ to the earliest of these four and keep its segment through the last. The retained segments of the four other fans meet $F_x$ only at their final leaves. Hence the rotation is legal and keeps the connections. The remaining fans avoid both colors. Cutting at $c$ as well as $a$ takes care of the initial step of a search.

All $v_y$ are distinct because the $c$-edges form a matching. Reserve $c$. Give each of the four centers $y$ a mark in its own part away from $a,c$. In \caseF\ first choose two missing colors per center. A conflict of these marks with another center's marks or fan yields \cref{lem:witness}. Otherwise one at each $y$ avoids $a$, and $c$ is present there. In \caseW\ use \cref{lem:supply}.

Process the four neighbors one at a time until two of them miss the same color. A processed neighbor will miss either the current version of $a$ or the fixed color $c$. In an operation at $y$ batch its mark with the $a$-marks of all still available $v$'s and any previously obtained center missing $a$. By \cref{lem:batch} these marks keep a common name, denoted again by $a$. Let $\alpha$ be the current mark at $y$.
\begin{itemize}
\item If $y,v_y$ are connected in $H_{\alpha,a}$, flip this path. The center $y$ now misses $a$. No other specified $a$-mark is on the path.
\item If they are separate, flip the component of one endpoint to make $y,v_y$ agree. If a previously processed center misses $a$, choose the component avoiding it. Write the common color on $yv_y$, freeing $c$ at $y$. The flip can cost at most one other unused $v$ its mark, since one path endpoint is already specified. Discard that neighbor if necessary.
\end{itemize}
Use \cref{lem:last} for each flip. In \caseW, protect the marks of all the still needed vertices in every selected certificate, including marks at isolated vertices. Each $v_y$ is private across certificates. At a shared center the transported marks are distinct because flips act as a permutation on marks there. A replacement consumes one such mark. At a fixed center the new $c$-marks are distinct because they come from different edges of a proper coloring. None coincides with a previously obtained $c$-mark, since that color was missing just before the replacement. The protected colors for the remaining center marks are in disjoint parts.

Unless two results already agree, at most one result of each kind has been obtained and at most three neighbors have been used or lost. Thus four suffice. Two agreeing centers give \cref{lem:witness} in \caseF. In \caseW\ use a reserved mark at $x$ in a fresh part and the three-vertex operation with these two neighbors. This gives a common color across one of the two wedges at $x$. Activate it. At each step keep a largest class of outcomes, of which there are only constantly many.
\end{proof}

\begin{lemma}[Different colors on an earlier fan]\label{lem:old}
In Test~5 of \cref{sec:level}, let two extensions $y_i v_i$, $i=1,2$, have the same incoming color $c$ and distinct new colors $a_i=\mu(v_i)$. Suppose the last earlier fan using $a_i$ is the same $F_z$ for both. Then their union admits an augmentation with the batch guarantees of \cref{sec:local}.
\end{lemma}
\begin{proof}
Keep the suffix of the old path from $z$ to $x$ and the two new centers. If any occurrence of $a_i$ has a different predecessor from its occurrence on $F_z$, we are done by \cref{lem:witness}. This includes a possible occurrence on the \emph{other} new fan.

We claim that both colors can be made unique to $F_z$ while keeping the family connected. No old fan after $z$ uses either color. For each $F_{y_i}$ that uses one or both, truncate it at the predecessor of the \emph{first} such spoke. Its new last leaf belongs to $F_z$, so the truncated fan is connected directly to $F_z$. A fan that uses neither color keeps its connection to $F_x$. This proves the claim without any rotation.

If $z$ already misses $c$, freeing $c$ at $y_1$ suffices. Otherwise we will free $c$ at both $y_1$ and $y_2$. Call this number $k\in\{1,2\}$. Choose $k$ distinct missing colors other than $c$ at $z$. This is possible since $z$ has an uncolored edge. Choose one missing color at each $y_i$ for $i\le k$. Any conflict of these marks with one another or with another retained fan gives two witnesses. Otherwise they avoid $a_1,a_2$ since both occur on $F_z$, and they avoid $c$ since it is present at the $y_i$. Reserve separate parts for these marks and for $a_1,a_2,c$.

For $i=1,\ldots,k$, apply the one-spoke operation at $z$ with the $i$th mark and extra vertex $v_i$. Unless we augment, $z,v_i$ now miss a common color outside all retained fans. Use the three-vertex operation at $y_i$ with $z,v_i$. Agreement with $z$ gives two witnesses. Otherwise recolor $y_i v_i$ as in \eqref{eq:replace}, freeing $c$ at $y_i$. Neither flip uses the part of $c$. The first iteration preserves the fan at $z$, including the second designated spoke and its predecessor. Even if the spokes are consecutive, the second color lies in a reserved part.

If every replacement succeeds, the two witnesses for $c$ are $z,y_1$ when $k=1$, and $y_1,y_2$ when $k=2$. This completes the proof.
\end{proof}

\subsection{Analysis of \alg{Extend-Coloring}}

\begin{proof}[Proof of \cref{thm:ext}]
In case \caseF\ we have $h\ge\lambda/(2g^4)$. In case \caseW\ we have $2hb\ge a_0\ge\lambda/O(\ell)$. Thus the early returns in \cref{sec:prepare} give the required gain. Otherwise \cref{lem:growth} and \cref{sec:pack} leave at least
\[
 \frac{h}{gL^{O(d+1)}}\quad\text{certificates in \caseF},\qquad
 \frac{hb}{L^{O(d+1)}}\quad\text{certificates in \caseW}.
\]
The two-witness case, the backward pass and \cref{lem:equal,lem:old} exhaust \cref{tab:cases}. Choosing a largest class and applying $O(d+1)$ successive local operations costs at most another factor of $\Loss$. Since $L^{O(d+1)}=\budget$, the gain is at least $\lambda/\budget$ in either case.

Only rotations move uncolored edges. They move each such edge within its own star. The work for each call to \cref{lem:batch} includes the number $f$ of instances. In \caseF\ their supports are disjoint, and in \caseW\ each has a private wedge identifier. The same bound holds for the local choices of \cref{lem:choices} by their disjoint edges. Thus $f=O(M)$ throughout. Adding the costs of the search levels and the batch operations yields $M\budget$ work and $\budget$ depth.
\end{proof}

\subsection{Choice of Parameters}\label{sec:trade}

The bound on the search depth comes from two terms. To exhaust $hq$ keys within $d$ levels, we choose $\log g$ of order $\ell/d$, with enough slack in \eqref{eq:param} for the losses in \cref{lem:growth}. In \cref{sec:sample} we reduce the number of contacts by a factor $\ell^{1/5}$ per recursive call at a constant loss in the number of lists. This costs a factor $2^{O(\ell/\log\ell)}$ in the number of available partners. It enters the branching rate \eqref{eq:branch} at every level. The factors $R$ and $g^j$ cancel in \eqref{eq:cancel}. Thus the remaining costs are
\[
      \underbrace{2^{O(\ell/d)}}_{\text{polynomial in }g}
      \cdot \underbrace{2^{O(d\ell/\log\ell)}}_{\text{loss over }d\text{ levels}} .
\]
Taking $d=\lceil\sqrt{\log(\ell+2)}\rceil$ balances them. The cost of $O(d+1)$ successive calls to \cref{lem:batch} fits in the second term.

\Needspace{10\baselineskip}
\section{Parallel Color-Type Sparsification}\label{sec:batch}

We now prove \cref{lem:batch,lem:last}. Our algorithm for \cref{lem:batch} adapts the type sparsification procedure of Assadi et al.~\cite{ABB26}. The same obstacle arises both during sparsification and when executing the final flips in \cref{lem:last}. A single alternating path can invalidate rotations at many other fans (\cref{ex:cross}). We first bound this interference.

\subsection{Intersections of Alternating Paths and Fans}\label{sec:exposure}

A query $(v,c)$ returns the neighbor joined to $v$ by color $c$, or reports that $c$ is missing. Start at any vertex and alternate queries for two colors until one is missing or a vertex repeats. We take a union bound over all starts and ordered pairs, so we can count from either end without conditioning on a particular endpoint. The implementation computes the components in parallel (\cref{sec:twocolor}).

Rotating a fan fully moves the color $c$ of $xU$ to $xV$, where $V$ is the predecessor of $U$. Call $(x,c),(U,c),(V,c)$ \emph{sensitive positions}. Each depends on the state of just one instance, even when several fans of the instance have the same predecessor mark. For closed fans sharing a center this is true since each color occurs there on only one spoke and the leaves are private.

\Needspace{13\baselineskip}
\begin{lemma}[Exposure]\label{lem:expose}
The following bounds hold simultaneously for every two-color component with failure probability $n^{-\omega(1)}$.
\begin{enumerate}
\item Suppose the centers are independent and each of a set of movable spokes independently chooses between two private leaf positions with equal probability, with the unused leaf missing the spoke color. A component traverses $O(\ell^2)$ movable spokes. For fans at distinct independent centers with disjoint leaf sets, the same bound holds when one independent fair bit per fan determines whether to rotate all its spokes together.
\item Suppose an instance with $s=O(d+1)$ fans independently stays in its original position with probability at least $3/4$ and assigns probability at least $1/(8s)$ to rotating each single fan fully, leaving the others in place. Any remaining probability may be assigned to a specified partial rotation of one fan. A component query encounters sensitive positions of $O((d+1)\ell^2)$ instances.
\end{enumerate}
For adaptive queries in one column, the bounds apply to previously unread choices, provided these choices still have their initial product distribution and their sensitive positions in the column are still the initial functions of those choices.
\end{lemma}

\begin{proof}
For (i), consider a walk entering a previously unvisited center from a leaf along a movable spoke. The corresponding bit was not queried earlier in this walk. A query at the center would already have visited it. A query at another possible leaf for this bit would either have entered the center or ended the walk. Thus each such entrance requires a fresh fair guess. The probability of $t$ successes is at most $2^{-t}$. In one of the two directions at least half of the movable spokes are traversed toward the center, up to a constant loss at a cut of a cycle.

For (ii), use two ways of exposing the same random experiment.

\subpara{The number of instances in their original position}
Reveal the full state at the first sensitive query to an instance. The next instance is determined by past answers and is nonoriginal with probability at most $1/4$. A Chernoff bound gives at least $t/2$ original states among the first $t$ except with probability $\exp(-\Omega(t))$. Pad a shorter walk by independent trials and take a union bound over $t\ge C\ell^2$. Apart from the two endpoint queries, each newly read original instance contributes a traversed spoke.

\subpara{The number of original spokes on a path}
Start the analysis afresh, revealing only successive physical answers. Count a trial just before asking at $U$ for the original color of $xU$ when $x$ has not been visited and all preceding answers for this instance agree with its original position. Only count instances unread at the start of the component query.

Rotating just the fan of $x$ fully is still consistent with all these answers. An earlier successful query of one of its original spokes would have visited $x$. An earlier missing-color answer would have ended the walk. Moreover a position originally occupied by an edge of another fan cannot be a destination of this single rotation in that color, by legality. These are all the ways an earlier answer could have distinguished the two positions. Hence the conditional probability of the single full rotation is at least its initial mass $1/(8s)$. In that state $U$ misses the queried color, so the walk stops. The probability of passing $t$ trials is at most
\[
       \bigl(1-1/(8s_{\max})\bigr)^t,\qquad
       s_{\max}=\max\{1,\max s\}.
\]
Each original instance contributing a traversed spoke gives a trial in at least one direction, up to a constant endpoint loss. A union bound over the two directions and all starts gives the desired bound on original instances. Combine the two estimates by a union bound. In particular the second argument never conditions on the full states exposed in the first.

\subpara{Adaptive queries}
Fix the public input and the local coins independent of the hidden states. After each component query expose the states touched by its sensitive questions. A transcript $h$ fixes all exposed states, indexed by $J(h)$. Conversely, changing any unread states leaves $h$ unchanged, by induction on the queries. Thus for initial states $\sigma_i$,
\[
 \Pr\!\left[(\sigma_i)_{i\notin J(h)}=z\mid h\right]
      =\prod_{i\notin J(h)}\Pr[\sigma_i=z_i].
\]
We apply the two counts to the next query under this distribution. In the second count we reveal only physical answers within that query.

A flip changes a sensitive occupied position only by traversing its edge, and a missing position only at an endpoint. Include both endpoint queries. Two walks from the same vertex with different first colors cover the component. The union bound covers both walks in the same graph. Hence the flip preserves every unread sensitive position, as required for the next query.
\end{proof}

\subsection{Simultaneous Flips (Proof of Lemma~\ref{lem:last})}\label{sec:screen}

\begin{proof}
Use the prescribed rotations. We obtain $\Omega(f)$ proposals with constant probability by the expectation hypothesis. The bound in \cref{lem:expose} fails with probability $n^{-\omega(1)}$. Repeat the selection and keep the largest feasible result. Instances consisting solely of marks need no rotation.

Draw an arc from a proposal to every other proposal whose required spoke or mark its flip touches. All required spokes and predecessor marks of a proposal in the original position are sensitive. Thus a component touches $O((d+1)\ell^2)$ such instances. Other marks of the working colors can occur only at endpoints, at most two by separability. A proposal after a partial rotation that finishes immediately uses only its specified endpoint marks. This bounds the outdegree by $O(\ell^4)$, or by two for marks alone.

Apply \cref{sec:conflict-sampling}. Index each protected edge or mark by its component in the unique working pair containing its color, if any. Store two distinct sampled identifiers per component. Flip each selected component once. On disjoint supports the assignments are simultaneous. For shared vertices see \cref{sec:back,lem:equal}. Each edge enters at most one two-color subgraph.
\end{proof}

\subsection{The Algorithm \alg{Sparsify-Types}}\label{sec:array}

Given a collection of marked instances as in \cref{lem:batch}, \alg{Sparsify-Types} restricts the possible color pairs in successive levels. In each level we move both coordinates of an instance to corresponding rows of two arrays. We retain the instances for which the moves succeed and all required rotations remain available.

The $\alpha$-coordinate consists of the mark of color $\alpha\in A$. The $\beta$-coordinate consists of the assigned marks of color $\beta\in B'$ and up to two designated spokes. All positions of one coordinate must acquire the same new color.

At the start of a level, the two colors lie in paired subpalettes of the same size $Q$, a power of two. All subpalettes are mutually disjoint. Initially trim $A,B'$ uniformly to the largest power of two no larger than the smaller size. By repetition this costs a factor of at most $O((d+1)^2)$.

\Needspace{9\baselineskip}
While $Q\ge\eta^4$, independently permute each subpalette into an array with $\eta$ rows and $Q/\eta$ columns. Write $a_{r,k}$ and $b_{s,l}$ for the entries of two paired arrays. For $\alpha=a_{r,k}$ and $\beta=b_{s,l}$ we seek the change shown in \cref{fig:columns},
\[
             (a_{r,k},b_{s,l})\ \longrightarrow\ (a_{t,k},b_{t,l})
\]
for some common row index $t$. The two colors stay in their respective columns, called the \emph{managing columns}. Restricting the next level to corresponding rows leaves only $Q/\eta$ possible partners per color.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\active/\source/\lbl/\tgt/\index/\titlelab in {0/1/2/\alpha/{\alpha'}/r/A,7.1/3/0/\beta/{\beta'}/s/B'}{
  \begin{scope}[shift={(\offset,0)}]
  \node[head] at (2.5,2.96) {Subpalette $\titlelab$};
  \fill[lightfill] (0,1.28) rectangle (5,1.92);
  \foreach \u in {0,...,5}{\draw[grayed!55,line width=.4pt] (\u,0)--(\u,2.56);}
  \foreach \u in {0,...,4}{\draw[grayed!55,line width=.4pt] (0,.64*\u)--(5,.64*\u);}
  \draw[ink,thick] (\active,0) rectangle ++(1,2.56);
  \coordinate (from) at (\active+.35,\source*.96+.32);
  \coordinate (to) at (\active+.35,1.60);
  \node[text=orangeedge] at (from){$\lbl$};
  \node[text=blueedge] at (to){$\tgt$};
  \node[left=4pt,text=orangeedge] at (0,\source*.96+.32){$\index$};
  \node[left=4pt,text=blueedge] at (0,1.6){$t$};
  \draw[move] ($(from)+(.4,0)$)--($(to)+(.4,0)$);
  \end{scope}}
\end{tikzpicture}
\caption{An instruction $(r,s,t)$ moves each coordinate within its own column. The new colors $\alpha',\beta'$ lie in different arrays but have the same row index $t$. These two rows form a pair of subpalettes for the next level.}\label{fig:columns}
\end{figure}

\para{Choosing the arrays}
Set $\kappa=\ell^4$. Require both managing columns of each retained instance to avoid its internal colors. Also check the row density bound~\eqref{eq:density} for the next level. Resample the arrays until at least half the instances meet both conditions (\cref{sec:row-sampling}). Let $f_0$ denote their number.

\para{Initial Fan Rotations}
Each instance containing fans independently chooses an initial position.
\begin{enumerate}
\item With probability $3/4$, keep all its fans in place.
\item With probability $1/8$, rotate a uniformly chosen single fan fully.
\item With probability $1/8$, make the instance active. If there is a single designated spoke, rotate up to its predecessor, stopping just before that spoke. In the two-spoke case the predecessors are already the uncolored leaves. Otherwise do nothing.
\end{enumerate}
Only the third state is active. Instances consisting solely of marks are always active. In an active instance $xU$ carries the designated color and $xV$ is uncolored, where $V$ is the predecessor of $U$. Moving the color to $xV$ moves the missing mark to $U$. Both positions are legal and private to this spoke. The move changes no edge of any other column. For a closed fan the last leaf carries one further mark of the designated color.

\para{Recoloring Within Columns}
Let $r_i,s_i$ be the two initial row indices of an active instance $i$. Generate
\[
                    T=\lfloor\eta^2/\kappa^2\rfloor
\]
independent uniform triples $(r,s,t)\in[\eta]^3$, shared by all columns and revealed in order. Instance $i$ is called only at the first occurrence of $(r,s)=(r_i,s_i)$. Its two columns try to transport their coordinates to row $t$. Neither is told whether the other succeeded.

Each active coordinate starts \emph{pending}. A \emph{protected} coordinate has reached its target and must retain its color. A \emph{discarded} coordinate makes no further requests at this level. On instruction $(r,s,t)$, each first-side column uses the colors in rows $r,t$ and each second-side column uses those in rows $s,t$. A component \emph{touches} a coordinate of either working color if it contains a designated edge or a marked position of that coordinate. Each column uses only its own colors in the common initial coloring and the changes it has made so far.
\begin{steps}{One instruction in a column}
\item Before revealing the triple, give every designated spoke of a pending or protected coordinate a fresh independent fair position. Leave discarded coordinates in place.
\item If the source row equals $t$, protect the called pending coordinates without a flip. Otherwise each called pending coordinate requests the components containing its edges and marks. Reject the request if any such component touches a protected coordinate of either working color.
\item Flip the union of the accepted requests, once per component. Protect accepted coordinates. Discard rejected coordinates and other pending coordinates touched by these flips.
\end{steps}
All requests in a column use the same ordered pair, so one flip per requested component suffices. A request includes all components of a coordinate. In particular, a designated spoke and the mark at its other possible leaf acquire the target color together. This allows the next instruction to resample the spoke position. The rejection rule preserves every protected color. Even if another column changes an internal spoke of the fan, both positions of the designated spoke remain private.

\subsection{Analysis of a Single Level}\label{sec:rowbound}

The initial fan positions persist throughout the level. The designated spokes are resampled at every instruction. We count instances reaching the target row on both sides and defer internal spokes to \cref{sec:commit}.

Fix the initial fan states. Let $f_1$ be the number of active instances. Write $A_j$ for the number of distinct active instances called in the first $j$ instructions, including those already discarded on one side. Then $\EE A_j\le jf_1/\eta^2$, and at most $2A_j$ coordinates are protected.

Condition on the past computations of all columns. The current spoke positions are resampled. By \cref{lem:expose}(i), for every possible row pair, a component touches at most $\kappa$ live coordinates in the column except with probability $n^{-\omega(1)}$. Missing colors add at most two endpoint marks. This conditioning is valid for the fresh positions. We use a different conditioning for the fixed internal rotations.

We first bound the number of coordinates discarded before their instruction. Each coordinate requests a constant number of components, and each active instance is called at most once. On histories satisfying the preceding load bounds, at most $O(\kappa A_j)$ instances have been called or lost a coordinate. Every remaining instance has probability $1/\eta^2$ of being called next.

Next we bound the number of rejections. Fix the fresh spoke positions before revealing the next triple. At most $2\eta$ ordered source--target pairs in a column include the current row of any particular protected coordinate. For each ordered pair the coordinate belongs to constantly many components meeting at most $O(\kappa)$ pending coordinates in total. Each such coordinate determines the opposite initial row, hence at most one triple for the ordered pair. Thus $O(\kappa\eta A_j)$ incidences of an instance and a triple are blocked by old protection. Dividing by $\eta^3$ gives expected loss $O(\kappa A_j/\eta^2)$.

Let $G_0$ count instances with both coordinates protected, ignoring damage to internal colors. Bound the loss on bad histories by $f_0$ per instruction. Summing the two estimates gives
\begin{align*}
 \EE[G_0\mid\text{initial fan states}]
 &\ge \frac{Tf_1}{\eta^2}
      -O\left(\frac{\kappa}{\eta^2}\sum_{j<T}\frac{jf_1}{\eta^2}\right)
      -f_0 n^{-\omega(1)}\\
 &\ge \frac{f_1}{2\kappa^2}-O(f_1/\kappa^3)-f_0 n^{-\omega(1)} .
\end{align*}
Since $\EE f_1\ge f_0/8$, we have $\EE G_0=\Omega(f_0/\kappa^2)$. This does not require concentration of the number called by an instruction.

\subsection{Preserving Fan Rotations (Proof of Lemma~\ref{lem:batch})}\label{sec:commit}

Fix one column. An instance $i$ with an internal color in this column is \emph{external} to it. Its two managing columns avoid all its internal colors. Consequently, knowing the active coordinates of the current column reveals no external state.

Simulate the requested components in a fixed order within each instruction. The column uses only its own projection of the coloring, its local positions, and the prescribed instructions. An absent edge gives no indication whether it is uncolored or colored elsewhere. Although the implementation computes all components, each decision uses only requested components identified by their minimum vertex. A query first reveals an external state when it reads a sensitive position. Moving a designated spoke in another column leaves this projection unchanged, even at a shared center where each color belongs to a unique spoke. Conditional on the history of this column alone, \cref{lem:expose}(ii) bounds the number of newly read external instances per component by $\kappa$ except with probability $n^{-\omega(1)}$.

Let $D_i$ be the set of external columns that read instance $i$ in this way. Every coordinate requests constantly many components at most once, even counting rejected requests. Summing over columns and using a union bound, with the claimed probability we have
\begin{equation}\label{eq:outside}
                    \sum_i |D_i|=O(\kappa f_0).
\end{equation}
An instance may be seen many times in a column, but contributes only once to that column. The sets $D_i$ need not be independent.

\para{Selecting Columns}
Independently retain the changes in each column with probability $\rho=\kappa^{-4}$. We say that this column \emph{commits}. Revert each remaining column to its position after the initial rotations. Every subset gives a proper coloring since column palettes are disjoint and only one column controls each pair of possible spoke positions.

For a doubly protected instance $i$, it suffices that its two managing columns commit and that none of $D_i$ commit. These are distinct columns. Conditional on the column computations, the probability of this event is $\rho^2(1-\rho)^{|D_i|}$. If $Y$ counts successes, then
\[
 \EE[Y\mid\text{column computations}]
 \ \ge\ \rho^2 G_0-\rho^3\sum_i|D_i|.
\]
Bounding the loss from failure of \eqref{eq:outside} by $f_0 n^{-\omega(1)}$ in expectation gives
$\EE Y\ge\Omega(f_0/\kappa^{10})-O(f_0/\kappa^{11})$.
Repeat with the same arrays and fresh fan states, instructions, and column decisions. By \cref{sec:trials} this suffices to retain at least $f_0/\kappa^{11}$ instances with the claimed probability.

\para{Restoring the Fans}
First put the designated spokes of each successful instance back at their original leaves with their new color. For each internal spoke, both its occupied position and the missing position to which it can move were either left untouched or restored with the initial column. This permits undoing the partial rotation. If a predecessor belongs to two fans, restore the moved fan first. This releases any original missing position that its rotation occupied. Each fan is then individually available, and the new coordinate colors lie outside the internal set. Restoration only permutes the colors used at a center. Thus it is also simultaneous for closed fans sharing a center. All other instances keep their current legal positions. The implementation can check restored lists and marks directly, without computing $D_i$.

\begin{proof}[Completion of the proof of \cref{lem:batch}]
Pair rows of equal index and recurse as in \cref{sec:row-sampling}. For $Q<\eta^4$ retain a most frequent type in each pair of subpalettes. This costs at most $\eta^8$ once. Types from different pairs are disjoint. The total loss is at most
\[
 O((d+1)^2)(2\kappa^{11})^{\sqrt\ell+1}\eta^8=\fast .
\]
Each edge belongs to at most one column. Computing components and aggregating requests takes $\wtO(M+q+f)$ work and polylogarithmic depth per instruction by \cref{sec:twocolor}. The $T$ instructions, $\eta$ trials per level, and at most $\sqrt\ell+1$ levels fit the stated bounds.
\end{proof}

\Needspace{15\baselineskip}
\phantomsection\appendix
\clearpage
\fancypagestyle{appendixopening}{\fancyhead[R]{\small\color{grayed}Appendices}}
\thispagestyle{appendixopening}

\section{Statement on the Use of AI}\label{sec:ai-use}

With the help of ChatGPT Astra 6.2, we developed a parallel $(\Delta+1)$-edge-coloring algorithm using $\wtO(mn^{1/3})$ work and $\wtO(\sqrt n)$ depth. We then used ChatGPT Astra 6.3 to improve the algorithm and refine its analysis, obtaining the bounds of \cref{thm:main}, namely $m^{1+o(1)}$ work and $n^{o(1)}$ depth. We used it to explore how intersections of Vizing fans can yield augmentations and to analyze how merging search paths by vertex and color affects both the work and the number of augmentations (\cref{sec:prepare,sec:search}). We also used it to examine when alternating paths can be flipped in parallel without invalidating subsequent fan rotations (\cref{sec:local,sec:batch}), to look for counterexamples to intermediate claims, and to revise the proofs.

Codex assisted with drafting the mathematical exposition and checking references. 

\Needspace{14\baselineskip}

\section{Auxiliary Fan Operations}\label{sec:fan-aux}

\subsection{Simultaneous Rotations of Closed Fans}\label{sec:closed-conf}

Consider a closed fan as in \eqref{eq:closed}. Fix $\alpha\in\miss(x)$ and let $\beta$ be the color of $xu_0$. The \emph{short} choice leaves the fan in the displayed position, with $xy$ uncolored. The \emph{long} choice rotates it to $u_t$. In either position the center misses $\alpha$ and the uncolored leaf misses $\beta$. If the two endpoints are in different components of $H_{\alpha,\beta}$, flipping just one of these components gives them a common missing color.

\begin{lemma}[Two rotations]\label{lem:closed}
For a closed fan, let $\alpha\in\miss(x)$. Either leaving the fan as in \eqref{eq:closed} or rotating it to $u_t$ places the endpoints of the uncolored edge in distinct components of $H_{\alpha,\beta}$.
\end{lemma}
\begin{proof}
Delete $xu_0$ from $H_{\alpha,\beta}$ and call the resulting graph $F$. The vertex $x$ is isolated in $F$. The short rotation adds $xu_0$ to $F$, while the long rotation adds $xy$. These are the only changes, since $\alpha$ is missing at $x$ and $\beta$ occurs on only one spoke. If $u_0$ and $y$ lie in distinct components of $F$, the short rotation works. Otherwise the path of $F$ joining $u_0$ and $y$ has these two vertices as endpoints, since both miss $\beta$ in $F$. It cannot contain $u_t$, which also misses $\beta$. After adding $xy$, the component of $x$ therefore avoids $u_t$, as required.
\end{proof}

Either choice can be necessary even for a fan of length two. \Cref{fig:rot} gives examples differing only in the position of one edge. Separation is with respect to the specified pair $\{\alpha,\beta\}$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \off/\side/\after in {0/0/0,3.52/0/1,7.48/1/0,11/1/1}{
\begin{scope}[shift={(\off,0)}]
 \coordinate (x) at (1.13,1.23); \coordinate (y) at (0,0);
 \coordinate (a) at (1.13,0); \coordinate (b) at (2.26,0);
 \ifnum\after=0
  \draw[gap] (x)--(y);
  \draw[edge] (x)--node[tag]{$2$}(a) (x)--node[tag]{$3$}(b);
 \else
  \draw[gap] (x)--(b);
  \draw[edge] (x)--node[tag]{$3$}(a) (x)--node[tag]{$2$}(y);
 \fi
 \ifnum\side=0
  \draw[edge,orangeedge] (y) .. controls (.15,-1.02) and (2.11,-1.02) .. node[tag]{$1$}(b);
 \else
  \draw[edge,orangeedge] (y)--node[tag]{$1$}(a);
 \fi
 \foreach \v in {x,y,a,b} {\node[vertex] at (\v){};}
 \node[above=1pt] at (x) {$x$};
 \node[left=1pt] at (y) {$y$};
 \node[below=1pt] at (a) {$u_0$};
 \node[right=1pt] at (b) {$u_1$};
\end{scope}}
\foreach \a in {0,7.48}{\draw[move] (\a+2.49,.77)--(\a+3.30,.77);}
\node[head] at (2.89,2) {(a) Only the short rotation separates};
\node[head] at (10.37,2) {(b) Only the long rotation separates};
\end{tikzpicture}
\caption{The same closed fan in two graphs, with $x$ missing $1$. Each arrow goes from the short to the long position. In (a) the long rotation joins $x$ to $u_1$ by the path $x,y,u_1$. In (b) the short position joins $x$ to $y$ by $x,u_0,y$. Dashed edges are uncolored.}\label{fig:rot}
\end{figure}

\begin{lemma}[Simultaneous rotations]\label{lem:closed-batch}
Let $f$ closed fans have independent centers, pairwise disjoint leaf sets, and distinct assigned missing colors at each shared center. If the types $\{\alpha,\beta\}$ are compatible, we can color at least $f/4$ additional edges in expectation in $\wtO(M+q+f)$ work and polylogarithmic depth. Every unsuccessful fan keeps one uncolored edge at its center.
\end{lemma}
\begin{proof}
Choose the short or long position for each fan independently with equal probability. Compute the components \emph{after} all rotations. Fix the choices of the other fans. Their rotations preserve the given fan, since the leaf sets are disjoint, and preserve all colors missing at its center. By \cref{lem:closed}, its endpoints lie in different components with probability at least $1/2$.

Independently flip each component of each distinct type with probability $1/2$. All requests on one component share its decision. Conditional on separation, the two endpoint marks agree with probability $1/2$, since exactly one of their two components must flip. When they agree, use the common color.

Two fans at the same center have distinct types. Indeed, the center misses each $\alpha$ and uses each $\beta$, so equality of the unordered types would force equality of the assigned center colors. Compatibility thus makes the types at a shared center disjoint. All successful assignments are proper, since the leaves are private. The expectation follows by linearity, and \cref{sec:twocolor} gives the cost.
\end{proof}

\subsection{Graphs of Small Maximum Degree}\label{sec:base}

We give the base case of \alg{Edge-Color} for $q\le g^4$. It takes $M\poly(q,\ell)$ work and $\poly(q,\ell)$ depth. Start with all edges uncolored. If $\lambda$ remain, assign each to one endpoint and take one edge at each of the resulting centers. There are at least $\lambda/q$ centers. A maximal independent set in the graph joining centers at distance at most two retains $\Omega(\lambda/q^3)$ centers with disjoint closed neighborhoods, since this graph has maximum degree $O(q^2)$.

Construct one maximal fan at each retained center. If at least half allow direct augmentations, perform those. Otherwise put the remaining fans in the form \eqref{eq:closed} and retain a most frequent type among at most $q^2$ possibilities. By \cref{lem:closed-batch,sec:trials}, this colors $\Omega(\lambda/q^5)$ edges with the required probability. Thus $O(q^5\ell)$ iterations suffice. Building the distance-two graph and tracing each fan one spoke at a time fit the stated bounds.

\subsection{Disjoint Choices at a Center (Proof of Lemma~\ref{lem:choices})}\label{sec:choices-proof}

\begin{proof}
Make a vertex for each colored leaf and each of the $p$ available uncolored leaves. Choose a missing color at every such leaf. Direct an arc from the leaf to the unique leaf whose spoke has this color, or to a sink labeled by the color if the center also misses it. All requests for the same missing color at the center use the same sink. The uncolored leaves have indegree zero.

Place a token at each available uncolored leaf. Consider a weakly connected component with $p'$ tokens. Ignore it if $p'=0$. If $p'=1$, follow successors from the token until a sink or the first repetition. This produces a direct choice or a closed fan after a rotation. Distinct direct choices end at distinct sinks and hence use distinct colors.

Suppose $p'\ge2$. The component is a tree oriented towards a sink or has a unique directed cycle. In the latter case cut one cycle arc and root the tree at its tail. Mark the arc from each child to its parent if the child's subtree has an odd number of tokens. At each vertex, pair the marked incoming arcs in order of child index, leaving the last one unpaired if necessary. Only the token on an unpaired arc continues through the vertex. This rule realizes the markings, since a nonroot vertex with a token has no children and every other nonroot vertex passes a token precisely when the number of marked incoming arcs is odd.

For each pair stop the two paths at the children, just before the common parent (\cref{fig:tokens}). Their last leaves request the same color. At most one path uses the parent, so all retained paths have disjoint leaf sets. Discard the possible unmatched token at the root. This gives $\lfloor p'/2\rfloor\ge p'/3$ pairs. Each leaf occurs at most once, giving total size at most $q$.

Subtree parities follow from a prefix sum along an Euler tour. We can therefore determine all pairings simultaneously. List ranking recovers the paths in $\wtO(q)$ work per center and polylogarithmic depth.

\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \v/\xp/\yp in {p/0/1.0,s/0/-1.0,a/2.65/1.0,b/2.65/-1.0,r/2.65/0,t/5.6/0}{
  \node[disc] (\v) at (\xp,\yp) {$\v$};}
\node[disc,draw=none,fill=none] (sink) at (8.25,0) {sink $4$};
\draw[move] (p)--node[tag]{$1$}(a);
\draw[move] (s)--node[tag]{$2$}(b);
\draw[aux] (a)--node[tag]{$3$}(t);
\draw[aux] (b)--node[tag]{$3$}(t);
\draw[edge,-Stealth] (r)--node[tag]{$3$}(t);
\draw[edge,-Stealth] (t)--node[tag]{$4$}(sink);
\foreach \v in {a,b} {\draw[orangeedge,thick] (\v) circle (10.3pt);}
\node[anchor=west,align=left,font=\small] at (9.42,0) {Pair at $t$\\Stop at $a,b$\\Pass $r$ to $t$};
\end{tikzpicture}
\caption{The successor graph at one center $x$. An arc is labeled by the color requested by its tail. The tokens from $p,s$ stop before $t$, giving lists $(p,a)$ and $(s,b)$. Only the token from $r$ uses $t$. Dashed arcs indicate the common request that forms the pair.}\label{fig:tokens}
\end{figure}

In \cref{fig:tokens}, the uncolored spokes are $xp,xs,xr$ and the edges $xa,xb,xt$ have colors $1,2,3$, respectively. Both rotations to $a,b$ are legal. Extending both to $t$ would try to move the same edge color twice. The unpaired token reaches a sink and is discarded by the rule for components with multiple tokens.

\Needspace{15\baselineskip}
\section{Long Fans with Disjoint Leaf Sets (Proof of Lemma~\ref{lem:disjoint})}\label{sec:long}
\sectionmark{Long Fans with Disjoint Leaf Sets}

We finish the proof of \cref{lem:disjoint}. The short-fan procedure requires the two columns of an instance to avoid its internal colors. A long fan may use almost the whole palette. We exploit this same feature to move the missing color at a center into a small prescribed set. Throughout this section the centers are distinct and independent, and the leaf sets are disjoint. Hence any subset of fans can rotate simultaneously.
\subsection{Recoloring the Spokes of a Long Fan}
\begin{lemma}[Changing the missing color at a center]\label{lem:route}
Each of $f$ such fans is given a missing color $\alpha$ at its center, a target color $\tau$, and at least $q/F$ eligible colored spokes, for $F=2\eta^4$. In $(M+q)\Loss$ work and $\Loss$ depth we can either augment $\Omega(f/\ell^4)$ times or retain at least $f/2$ available fans whose new center marks lie in the same part as their respective targets in a common partition of $[q]$ into parts of size $O(F\ell^2)$. A designated ineligible first spoke and a mark of its color at the last leaf, as in \eqref{eq:closed}, may be preserved.
\end{lemma}

\begin{proof}
The set
\[
 D_x=\{\text{current mark at }x\}\ \cup\
     \{\text{colors on the eligible spokes of }F_x\}
\]
is invariant for each surviving fan. The main operation exchanges the assigned missing color at $x$ with the color of an eligible spoke. We perform many such exchanges at once. Choose a matching on the colors. A fan requests the pair containing its assigned color only when the other color in that pair occurs on an eligible spoke.

Suppose $\alpha$ is paired with the color $c$ of an eligible spoke $xU$ with predecessor $V$. For the component queries, delete the colored spokes of all surviving fans, including the ineligible spokes and the spokes of fans making no request. Call the resulting $\{\alpha,c\}$-subgraph the \emph{fixed graph}. In this graph $x$ is isolated, and $U,V$ miss $c$.

If $U,V$ are connected in the fixed graph, they are the endpoints of a path. Restoring $xU$ gives the path from $x$ to $V$ in the actual coloring with all fans in place. No other spoke can enter it. Internal vertices already have both colors, and the relevant leaves and centers are private. Flip the path. The color at $xU$ becomes $\alpha$, the predecessor misses $\alpha$, and $x$ misses $c$. This preserves the fan and $D_x$. All such exchanges can be done together. Within a color pair the paths are disjoint, and different pairs use disjoint colors. Deleting the spokes again leaves the same components in each fixed graph for the matching of colors, so the classification of the remaining requests is unchanged.

\subpara{Disconnected endpoints}
Keep the requesting fan in place for the moment. Every other surviving fan chooses independently between its current position and a full rotation, with equal probabilities. We claim that $x$ and $V$ are disconnected in the resulting two-color graph with probability at least $1/2$.

It suffices to check whether $U$ and $V$ can become connected before putting back $xU$. If $V$ is isolated in the fixed graph, it cannot acquire an edge from another fan. Otherwise follow its fixed path to the other endpoint $z$. Internal vertices cannot acquire another edge of the pair.
\begin{itemize}
\item If $z$ is not a surviving center, at most one other fan can supply its missing color there, and only in one of its two positions. The requesting fan itself contributes no other edge of the pair.
\item If $z$ is another center, it already has one fixed edge of the pair. At most one spoke of the pair can be added there. Fix all other choices and defer only this fan's bit. Before adding that spoke, its two possible leaves and $U$ are three distinct vertices of degree at most one. At most one of the possible leaves can lie in the component of $U$. Again at most one choice joins $U$ to $V$.
\end{itemize}
The argument does not require independent choices for different spokes of one fan.

Let $z_0$ be the number of requests with $U,V$ disconnected in the fixed graph, before any rotations. Randomize every surviving fan, including the requesting fans. Each of these $z_0$ fans stays put with $x,V$ separate with probability at least $1/4$. In that case flip the component of $x$, rotate up to $V$ and color $xV$ with $c$. By repetition, a constant fraction of the $z_0$ requests have this option simultaneously. \Cref{lem:expose}(i) and the selection argument of \cref{sec:screen} give $\Omega(z_0/\ell^4)$ simultaneous augmentations. Count as conflicts both traversed spokes and required missing positions. Restore all undamaged survivors. A full rotation only exchanges the occupied and spare positions for each spoke. Damage to a required position must therefore traverse an actual spoke or change an endpoint mark, also for a fan in its rotated position.

Discard all $z_0$ requesting fans of this second kind and any other fans damaged by the selected flips. The preceding bound pays for all $z_0$, including the unsuccessful requests. By the same exposure bound each actual flip damages only $O(\ell^4)$ additional fans. An ineligible terminal color has its spoke among the deleted spokes, and its required missing positions are checked at the endpoints. Thus the total number of discarded fans is $O(\ell^4)$ times the number of augmentations.

\para{Choosing the Target Part}
Choose a uniform random ordering of the palette and bisect parts larger than $2k$, where $k=\lceil C F\ell^2\rceil$. Every child part $P$ has size at least $k$. A hypergeometric lower tail and a union bound, taken before any exchange, give
\[
                   |P\cap D_x|\ge |P|/(2F)
\]
simultaneously for all $x$ and all child parts. The invariance of $D_x$ makes this one event sufficient for the entire procedure.

Initially each mark and its target are in the same part. At a split, repeatedly choose fresh uniform matchings within the parent parts, adding a dummy color if necessary. A fan whose mark is in the wrong half applies exactly when its partner lies in $D_x$ in the target half. Conditioned on all previous outcomes the probability is at least $1/(6F)$. It then reaches the right half or is discarded. After $O(F\ell^2)$ repetitions per split, every surviving fan reaches its target part with the required probability. If more than half were discarded we already have the required gain. Each repetition needs only a constant number of types of graph scans, with polylogarithmic amplification, since the pairs are disjoint. This proves the lemma.
\end{proof}

\subsection{Coloring Disjoint Fans}
\begin{proof}[Proof of \cref{lem:disjoint}]
We handle maximal fans first. We then use this case to treat centers with a common missing color. Finally we reduce long prefixes to this second case. At each division into cases we keep a largest class.
\begin{enumerate}
\item \emph{Maximal fans.} Direct augmentations are immediate. For closed fans use \cref{sec:local} if there are at most $q/\eta^2$ internal colors. Otherwise use \cref{lem:route}, keeping the first colored spoke ineligible and taking its color $\beta$ as target. All other colored spokes are eligible. If we still need more augmentations, keep a most frequent ordered pair in each final part, losing only $O((F\ell^2)^2)$. Apply \cref{lem:closed}.
\item \emph{Centers with a common missing color.} Build fresh maximal fans at these centers. Apply \cref{lem:prefix}(i). Each pair can be rotated to its common leaf, since the strict prefixes are disjoint and avoid the meeting leaves. The common center color lets us activate the resulting $u$-fans. Entire lists are handled by the first case. The list sizes and meeting incidences cost $O(Bfq)$, which is affordable by the hypotheses.
\item \emph{Long prefixes.} Keep the first $r_*$ colored spokes and make them all eligible. We have $r_*\ge q/F$. Use one common target for every center in \cref{lem:route}. If necessary take the most frequent new missing color in that one target part and use the second case.
\end{enumerate}
The number of reductions is constant. The loss, the work per edge, and the depth are all bounded by $\Loss$.
\end{proof}

\Needspace{14\baselineskip}
\section{Selecting Prefixes of Ordered Lists (Proof of Lemma~\ref{lem:prefix})}\label{sec:prefix}
\sectionmark{Selecting Prefixes of Ordered Lists}

We prove \cref{lem:prefix}. Represent the lists by vertices of a multigraph. For every element shared by two lists add a distinct edge, which we call a \emph{contact}. Order the incident contacts at each vertex by their positions in its list, breaking ties by identifier. This gives strict preferences at each vertex. The graph has at most $(B-1)T/2$ edges. Two lists can order their common contacts differently.

We may select a matching and, when allowed, also select some unmatched vertices as entire lists. The stopping point of an entire list is after its final position. A contact is \emph{blocking} if both endpoints are selected and it occurs strictly before both stops. We seek a large selection without blocking contacts. Solving this problem in the refined orders suffices for physical strict prefixes. In particular, unselected lists impose no requirement.

\subsection{Sparse Preference Lists}\label{sec:sparse}

We use the proposal and rotation method for stable roommates~\cite{Irving}. To bound the depth, we truncate long rotations and repair the two ends. The number of contacts removed by a truncation will pay for these repairs. In this appendix a rotation refers to the preference lists.

\begin{lemma}\label{lem:sparse}
Let the preference graph have $s$ vertices, at most $sD_0$ contacts and maximum degree $O(D_0)$, for $D_0\ge1$. Suppose entire lists are allowed, or a matching of size at least $s/3$ exists. We can select $\Omega(s)$ pairs or entire lists without blocking contacts. The work is
\[
          (1+s)\,2^{O(D_0\log(D_0+2))}\polylog n,
\]
and the depth omits $1+s$. We only use this for $D_0\log(D_0+2)=o(\ell)$.
\end{lemma}

\begin{proof}
A deletion always removes a contact at both ends. We refer to the first and last remaining contacts of a vertex as its head and tail.

\para{The Proposal Phase}
In each round every nonempty vertex proposes along its head. Each recipient cuts its list immediately after its favorite proposal. All cuts use the lists at the start of the round. Each surviving proposal is now the head of its sender and the tail of its recipient. A vertex that has received a proposal keeps receiving one. Its held proposal is the sender's head and can be lost only when the recipient gets a better proposal.

Stop when the number of nonempty vertices exceeds the number of held proposals by at most $s/1000$. Otherwise at least $s/1000$ proposals have been rejected in this round and each deleted edge accounts for at most two. Thus $O(D_0+1)$ rounds suffice. Every deleted edge has a recipient endpoint at which all surviving choices are strictly better. This endpoint still holds a proposal when we stop. We may therefore select all now empty vertices as entire lists if allowed. In the matching-only case at least $s/3$ vertices remain nonempty, one from each of the promised disjoint edges.

The nonempty vertices without a held outgoing proposal and those without a held incoming proposal are equinumerous. Pair the two sets arbitrarily. Insert an artificial contact at the head of the former and the tail of the latter. For a self-pair use a new vertex and two different artificial contacts, one in each direction. We obtain a permutation $\pi$ of the live vertices. Every head at $i$ is the tail at $\pi(i)$. The artificial contacts will never be output. They leave the relative order of all real contacts unchanged.

\para{Rotations and Truncated Paths}
A vertex of list length one is in a mutual pair of such vertices. At every vertex $i$ of length at least two, let $w(i)$ be the other endpoint of its second contact, and put
\[
                 p(i)=\pi^{-1}(w(i)).
\]
The second contact is not the tail at $w(i)$, since that would make it the head at $i$. Hence $p(i)$ also has length at least two. The map $p$ may have loops.

Put $k_0=\lceil 10000(D_0+1)\rceil$. From each vertex of length greater than two, follow $p$ for $k_0$ steps. If a vertex repeats, use only the resulting cycle. Otherwise use the whole simple path $v_0,\ldots,v_{k_0}$. Write $U$ for all vertices of the path or cycle and $S$ for the senders, namely $U$ except for the last vertex of a path. Choose a maximal collection whose sets $U\cup\pi(U)$ are disjoint.

Each $i\in S$ proposes along its second contact. The recipients are the distinct vertices $\pi(p(S))$. Cut each recipient's list immediately after this new contact. For a path also delete the tail at $\pi(v_0)$, the only vertex of $\pi(U)$ not receiving a proposal. Make all cuts simultaneously, using the old lists, and delete the union of the cut contacts at both endpoints.

\subpara{Failed proposals}
The vertices losing their old heads are exactly $U$. Indeed, every recipient in $\pi(U)$ loses its tail, while every cut preserves the old head at the cutting end. A new proposal survives at its receiving end. It can fail only if the sender's own cut keeps just its old head. That head is deleted by its opposite endpoint, so the sender becomes empty. Every successful new contact becomes the new head and the opposite tail. Only a path's last vertex can become empty without being a failed sender. Thus if a structure has $q_0$ failures and $z$ vertices becoming empty, then
\begin{equation}\label{eq:cuts}
 z=q_0\quad\text{on a cycle},\qquad q_0\le z\le q_0+1\quad\text{on a path}.
\end{equation}

Apart from the possible exception $i=\pi(v_0)$ on a path, a failed sender $i$ received a proposal along the reverse of its old head. Consequently $j=\pi(i)$ was a sender, with that contact both second and last. Its list had length two. The same contact is deleted, so $j$ fails as well. Offer the old head $i\to j$ for immediate output. The offers have indegree and outdegree at most one. Take a maximal vertex-disjoint set of them, then ignore artificial contacts. Before ignoring them this gives at least $q_0/3$ offers on a cycle and $(q_0-1)/3$ on a path. Indeed, an offer can exclude at most two others.

To verify that an immediate output is safe, consider the offer $i\to j$. At $i$ it is the old head. At $j$ only the old head is earlier, and it is the old tail at its opposite endpoint. The latter cannot later use a real contact worse than that tail. This argument also covers other outputs in the same round. Every contact deleted in an earlier round was cut at an endpoint that preferred all its then surviving choices. Induction over the rounds rules out blocking contacts, including those with an earlier output.

\subpara{Restoring the correspondence}
Suppose there were $s'$ live vertices and the chosen structures have $b_0$ paths, $Q_0$ failures and $Z_0$ vertices becoming empty. The old heads outside the chosen structures and the surviving new proposals give exactly $s'-b_0-Q_0$ head--tail correspondences. After removing empty lists, the deficit is $b_0+Q_0-Z_0\in[0,b_0]$ by \eqref{eq:cuts}. Repair it as before with at most $2b_0$ new contacts. A point now missing an outgoing proposal lost its old head. A point missing an incoming one lost its old tail. If it lost both, they were different. Thus repair does not increase old list lengths, and new vertices have length two.

Every chosen path deletes at least $k_0$ distinct contacts, since a head used in both directions would be a mutual pair of length one. Each chosen cycle deletes at least one. If $b_*$ paths are used over all rounds, then
\[
 k_0 b_*\le sD_0+2(s/1000+b_*),\qquad b_*\le s/5000 .
\]
Stop when fewer than $s/100$ vertices have list length greater than two. Take a maximal disjoint subset of heads pointing to vertices of length at most two, then remove artificial contacts. The safety argument for immediate outputs applies unchanged. Write $s_1$ for the number of nonempty vertices after the initial proposals. Every vertex counted by $s_1$ either became empty or was live at the end. By \eqref{eq:cuts} at most two vertices per path are lost in converting this count into offers. Each artificial contact can be selected at most once since both endpoints of an immediate output become empty. The number of real pairs is therefore at least
\[
 (s_1-2b_*-s/100)/3-2(s/1000+b_*).
\]
In the matching-only case $s_1\ge s/3$. In the other case add the $s-s_1$ entire lists taken at the start. Either way we have $\Omega(s)$ selections.

\subpara{Parallel implementation}
Every vertex has $O(D_0+1)$ preimages under $p$, since they all have their second contact at the same vertex. Hence any given vertex can occur in $U\cup\pi(U)$ for at most $2^{O(D_0\log(D_0+2))}$ starts. We can explicitly list the conflicts of the proposed structures and take a maximal independent set. While at least $s/100$ starts remain we select at least $s/2^{O(D_0\log(D_0+2))}$ structures per round. Even after repairs each cycle decreases the number of live contacts by at least one and each path by at least $k_0-2$ in aggregate. The number of rounds and the cost per round give the claimed bounds.
\end{proof}

\subsection{Sampling the Preference Lists}\label{sec:sample}

Allow either entire lists or a matching-only call accompanied by a perfect matching on its vertices. We first obtain $s/\Loss$ selections with no blocking contact. At $s\le\ell^2$ one selection suffices. If matching is required, take the endpoints of a given matching edge but choose their contact minimizing the sum of the two ranks. This last step rules out a block by an earlier contact between those very endpoints. When there are no contacts we can take all the lists.

Let $E$ denote the current number of contacts and set $k=\max\{2,\lceil\ell^{1/5}\rceil\}$. Uniformly sample with replacement
\[
                  r=\lceil C(s\log(k+2)+\ell^2)k\rceil
\]
contacts, using all of them if $E\le r$. Remove duplicate identifiers and include the given perfect matching if present. The orders on this sample are the restrictions of the original orders.

\begin{claim}
With failure probability $n^{-\omega(1)}$, any selection with no blocking contact in the sample has at most $E/k$ blocking contacts in the original instance.
\end{claim}
\begin{proof}
Treat unselected vertices as having empty prefixes. If a vertex has degree $e_i$, round its prefix length in contacts down to a multiple of $\max\{1,\lceil e_i/(8k)\rceil\}$. There are $O(k)$ choices per vertex. At most $e_i/(8k)$ incidences are lost there, hence at most $E/(4k)$ in total. More than $E/k$ blocks leave more than $E/(2k)$ after rounding. The probability of missing a fixed such set is at most $\exp(-r/(2k))$. A union bound over $(C'k)^s$ rounded vectors proves the claim for a sufficiently large absolute $C$.
\end{proof}

Take $D_0=\lceil r/s\rceil+2=O(k\log(k+2))$. Drop vertices with degree in the sample above $200D_0$, losing at most $s/100$ vertices. A perfect matching, if given, leaves a matching of size at least one third of the number of remaining vertices. Apply \cref{lem:sparse} and obtain $u=\Omega(s)$ selections. In the original input, take a maximal matching of the blocking contacts. If its size is at most $u/4$, discard selections touching its endpoints. At least $u/2$ remain and no block survives. Otherwise recurse on the vertices of that matching, restricting each list to its selected strict prefix and carrying the matching as a perfect matching. Deleting a contact at both ends can leave gaps in the local orders. A contact preceding both new stops also preceded both old stops. It was therefore retained in the recursive instance. This is exactly the implication needed to rule out blocks in the original orders.

There is only one recursive call at any level. The number of contacts decreases by a factor of at least $k$. Thus the number of levels is $O(\ell/\log(\ell+2))$, and a constant loss per level costs $\Loss$ in all. The work per level is linear in the explicit input length times $\Loss$, since $D_0\log(D_0+2)=O(\ell^{1/5}\log^2(\ell+2))$. Depth is $\Loss$.

For \cref{lem:prefix}(i), build all contacts by grouping equal elements. After the selection, if a pair's meeting point lies in another selected strict prefix, draw an arc from the pair to that selection. Strict prefixes are disjoint, hence the outdegree is at most one. The directed selection rule retains a constant fraction, as required.

\subsection{Selecting Distinct Partners}\label{sec:copies}

For \cref{lem:prefix}(ii) we need several possible partners for a list. Make $g$ copies of each of the $h$ lists. For each \emph{unordered pair of original lists} independently choose a uniform pair of copy indices in $[g]^2$. Give all contacts of this pair to these two copies, preserving their local orders. Keep empty copies as well. The number of contacts is unchanged. Any matching on the copies uses each original pair at most once.

Use \cref{sec:sample} with entire lists allowed. If we obtain $u$ selections, set
\[
 Q=\lceil hg/u\rceil\le\Loss,\qquad r=\lfloor g/(16Q)\rfloor\ge g/(32Q).
\]
Retain each original list $x$ with at least $r$ selected copies. Map their stops back to original positions, using one past the end for an entire copy. Let $p_x$ be the $r$th largest of these positions. Fix $r$ of the selected copies stopping at or after $p_x$ and denote their indices by $R_x$.

Suppose a contact of $x,y$ occurs strictly before both $p_x$ and $p_y$. Its indices cannot lie in $R_x\times R_y$, since it would then block the selection on the copies. For fixed $r$, retained lists, positions, and sets $R_x$, the probability of avoiding all these rectangles is $(1-r^2/g^2)^a$, where $a$ is the number of distinct pairs with such a contact. Although our choices depend on the sample, there are at most $g(2^g(T+3))^h$ possible specifications. A union bound gives, simultaneously for all successful specifications,
\[
 a\le C\big(hg+h\log(T+3)+\ell^2\big)g^2/r^2=O(hgQ^2).
\]
Here $T$ is polynomially bounded and $g$ dominates $\ell^2$. Now include position $p_x$ if it is an actual position. This adds at most $h(B-1)$ intersecting pairs. Since $B=O(\ell)$, this adds $O(hg)$ edges. In the resulting intersection graph with $e_K$ edges, remove vertices of degree greater than
\[
                \max\{1,\lceil 64Qe_K/h\rceil\}=O(gQ^3).
\]
At most $h/(32Q)$ vertices are removed.

If at least $hg/(2Q)$ copies are selected whole, at least $7h/(16Q)$ lists have $r$ such copies, hence are retained whole. At least $13h/(32Q)$ remain after the degree cut. A maximal independent set among them gives $h/(g\Loss)$ disjoint entire lists.

Otherwise there are at least $hg/(2Q)$ matched pairs of copies. Keep pairs between retained originals with both stops at or before the corresponding positions $p_x$. Each original list loses at most $r-1$ endpoints in this test, including lists with too few selected copies. Removing high-degree vertices costs at most another $gh/(32Q)$ pairs. The remaining pairs give a simple graph $J$ of maximum degree at most $g$ and size at least
\[
              hg/(2Q)-hr-gh/(32Q)\ge 13hg/(32Q).
\]
Each such edge certifies an intersection of the retained prefixes. The copy graph and the actual intersection graph can both be built by sorting the $O(BT+hg)$ records. This proves \cref{lem:prefix}.

\Needspace{13\baselineskip}
\section{Sampling Bounds}\label{sec:sampling}

\subsection{Repeating a Trial}\label{sec:trials}

Let $Z\in[0,f]$ be the gain in one trial, with $\EE Z\ge f/a$ for $a\ge1$. Since
\[
   \EE Z\le f/(2a)+f\Pr[Z\ge f/(2a)],
\]
a gain of at least $f/(2a)$ has probability at least $1/(2a)$. Run $O(a\ell^2)$ independent trials from the same partial coloring, retain the best valid result, and commit only its changes. The failure probability is $\exp(-\Omega(\ell^2))=n^{-\omega(1)}$. This argument applies conditionally on all previous steps. Successes within a trial may be dependent.

\subsection{Partitioning the Palette}\label{sec:palette}

We frequently wish to keep certain colors unchanged while operating on others. Each candidate specifies $O(d+1)$ colors and assigns them to $O(d+1)$ disjoint parts of $[q]$, each of size at least $q/(C(d+1))$ for an absolute $C$. Assignments must be consistent within each candidate. In the large-palette regime $q>g^4$, a random partition with these sizes respects each candidate with probability at least $(C'(d+1))^{-O(d+1)}$, by exposing its distinct colors in order. By repetition we retain this fraction up to a constant. We call a part \emph{reserved} until we first use it. No flip involves a reserved color. Any temporary rotations involving it will be undone on the candidates we keep.

\subsection{Sampling in Conflict Graphs}\label{sec:conflict-sampling}

Suppose $f$ candidates have a directed conflict graph of maximum outdegree $D_0$, with an arc in at least one direction for each incompatible pair. One can retain $\Omega(f/(D_0+1))$ pairwise compatible candidates without listing its arcs. It suffices to check whether a candidate has a sampled out-neighbor. Sample with probability $p=1/(16(D_0+1))$ and discard each sampled tail of a sampled arc. For $fp\ge32$, a binomial lower tail and Markov's inequality give a constant probability of at least $fp/2$ samples and at most $fp/4$ sampled arcs. Otherwise one candidate suffices. We use $O(\ell^2)$ trials, trying all powers of two for the degree bound if necessary. For shared resources, storing two distinct sampled identifiers at each resource suffices.

\subsection{Assigning Missing Colors (Proof of Lemma~\ref{lem:supply})}\label{sec:supply-proof}

\begin{proof}
Every participating center is incident to a wedge of its certificate. Since the identifiers are disjoint, a center belongs to at most $2b$ certificates. It misses at least $b$ colors. Partition the palette as in \cref{sec:palette} into $r=O(d+1)$ parts of size at least $q/(4r)$. Allocate disjoint parts to fresh and prescribed roles. By a hypergeometric tail bound, each center has at least $b/(8r)$ missing colors per part except with probability $\exp(-\Omega(b/r))$.

Independently sample each certificate with probability $1/(128r)$. Before checking any specified colors, the expected number sampled at a center is at most $b/(64r)$. Thus all requests fit except with probability $n^{-\omega(1)}$, since $b\ge g^4$. There is no need to condition the partition on any prescribed color. Bad trials cost at most their probability times the total number of certificates in the expectation bound of \cref{sec:trials}. Check the specified colors, repeat, and assign fresh marks by rank at each center within each part.
\end{proof}

\Needspace{11\baselineskip}
\subsection{The Distribution of Internal Colors}\label{sec:row-sampling}

We justify the selection of arrays in \cref{sec:array}. At the start of level $j$, counting from zero, each retained instance with internal color set $I$ satisfies
\begin{equation}\label{eq:density}
                  |I\cap P|/Q\le(j+1)/(\kappa\eta).
\end{equation}
for each current subpalette $P$ of size $Q$. Initially $|I|\le q/\eta^2$ and $Q=\Omega(q/(d+1))$, proving the bound for $j=0$.

A row of size $Q'=Q/\eta$ has expected intersection with $I$ at most $Q'(j+1)/(\kappa\eta)$. A hypergeometric tail bound shows that its density exceeds $(j+2)/(\kappa\eta)$ with probability at most $\exp(-\Omega(Q'/((j+2)\kappa\eta)))$. Since $Q'\ge\eta^3$ and there are at most $\sqrt\ell+1$ levels, a union bound covers all instances and rows. This maintains \eqref{eq:density} for the next level.

In either array, the requested color is outside $I$. The probability that the rest of its column meets $I$ is at most $(\eta-1)|I\cap P|/(Q-1)=o(1)$. The expected fraction of instances failing either column test is therefore $o(1)$. By Markov's inequality we can retain at least half the instances while meeting the row bounds with constant probability. Resample until both tests pass. It suffices to check the nonempty incidences of internal color sets with rows and columns. No fan position has yet been randomized at this level.

\Needspace{12\baselineskip}
\section{Implementation on a CRCW PRAM}\label{sec:impl}

We use a CRCW PRAM with $O(\log(n+2))$-bit words and independent random bits. Work counts operations and depth measures the longest chain of dependencies. We use sorting, scans, list ranking, connected components, spanning forests, Euler tours, and maximal matchings in near-linear work and polylogarithmic depth on explicitly represented inputs. All asymptotic estimates are for sufficiently large $n$.

\subsection{Parallel Primitives}

Sorting, compaction, and segmented sums on $s$ records take $\wtO(1+s)$ work and polylogarithmic depth by sorting networks and balanced trees. Sort colored incidences by vertex and color. The gaps between used colors, including the end gaps, represent all missing colors. Prefix sums of the gap lengths and a binary search locate the $i$th missing color. Hence assigning distinct missing colors at one vertex takes work linear in the input and output sizes up to logarithmic factors.

\para{Maximal Independent Sets and Matchings}
For a power-of-two upper bound $D_0$ on the current maximum degree, sample vertices independently with probability $1/(4D_0)$. Take each sample without a sampled neighbor and delete it and its neighbors. A vertex $v$ of degree at least $D_0/2$ disappears with probability at least $1/16$. Indeed, for each neighbor $u$ consider the event that $u$ is sampled and no other vertex of $N(u)\cup N(v)$ is sampled. These events are disjoint, each of probability at least $1/(8D_0)$. After $O(\ell^2)$ repetitions halve the bound, checking the current degrees. Include remaining isolated vertices. For maximal matching, use one representative per pair of endpoints and apply the same algorithm to the implicit line graph. Degrees and the presence of sampled neighbors are obtained by sums at the two endpoints. We never enumerate adjacent edge pairs.

\para{Connected Components and List Ranking}
Each nonisolated vertex chooses one neighbor, then all vertices toss independent fair coins. Contract every tails vertex whose chosen neighbor is heads into that neighbor, and remove loops. The contracted edges form stars. The expected number of remaining nonisolated vertices is at most three quarters of its previous value. After $O(\ell^2)$ rounds we have the components with the required probability, by Markov's inequality. Keeping contraction edges gives a spanning forest.

Use pointer doubling for list ranks and minimum identifiers on cycles. A cyclic order at each vertex of a tree defines an Euler tour of its directed edges. Prefix sums on this tour give depths and subtree intervals, hence the parities in \cref{lem:choices}.

In a graph of successors, add self-loops at sinks. After doubling past the number of vertices all images lie on cycles. Cut the outgoing edge at one such image per weak component to obtain a rooted tree. To recover a fan from a given start, list its ancestors to the root. Continue from the old successor of the root until the first intersection with this list. Subtree intervals, depths, and a minimum suffice for both portions.

\para{Euler Tours}
Pair half-edges at each vertex. Following graph edges and then local pairs decomposes the graph into closed walks. Orient each by list ranking. Construct a bipartite graph between walks and the vertices they visit, storing one occurrence per incidence. Take a spanning forest. At every original vertex cyclically permute the successors of the occurrences on incident forest edges. These changes are simultaneous since they modify different occurrences. To see that they splice the walks into one tour per component, consider the original vertices in any order. Each time the selected walks are in different tours, since otherwise the forest would contain a cycle. Finally cut and start each tour at the required vertex.

\subsection{Computing Alternating Paths in Parallel}\label{sec:twocolor}

Consider $r$ requests $(P,v)$ for the component of $v$ in the subgraph of a color pair $P$. Suppose distinct pairs are disjoint. Index each participating color by its pair. For each participating edge $uv$ of type $P$, link records $(P,u)$ and $(P,v)$. Include the queried positions, even if isolated. Sorting identifies equal records. The resulting graph has at most $M$ edges and $2M+r$ vertices.

Compute connected components and label each by its least vertex identifier within its pair. A component test after the rotations in \cref{sec:closed-conf} now compares two labels. For path ranks, point each directed edge to the unique next directed edge without immediate reversal, or to a null successor at an endpoint. After $i$ rounds of doubling we know the edge $2^i$ steps ahead or the terminal vertex and its distance. A path of length $n-1$ needs $O(\log n)$ rounds.

Aggregate requests by component and broadcast one flip decision to its edges and marks. A path of length $k$ with $r'$ requests uses $O(k+r')$ records. Altogether the cost is $\wtO(M+q+r)$ work and polylogarithmic depth, also for a constant number of graph copies.

\subsection{Uniformity and Success Probability}\label{sec:success}

Compute the parameters in \eqref{eq:param} once. In particular $d$ is the least integer $i$ with $2^{i^2}\ge\ell+2$. Round thresholds to integers. The algorithm compares actual counts and keeps a largest successful class. $L$ and the exponents hidden in asymptotic notation occur only in the analysis. A constant success probability requires $O(\ell^2)$ trials. For a loss of $\poly(\ell)(C(d+1))^{O(d+1)}$ in the expectation bound, $\eta$ trials suffice by \cref{sec:trials}.

Sort independent $\ell^2$-bit keys to sample permutations, rejecting ties. Sample integers in a given range by binary rejection sampling. At most $\ell^2$ attempts per choice suffice except with probability $n^{-\omega(1)}$.

For the union bound, cap the computation at $(n+2)^{30}$ operations using saturating counts before allocation and a parallel sum per synchronous batch. Each probability estimate conditions on the input and on the history preceding its fresh choices. In \cref{sec:batch} we first use the history of one column and then combine the estimates for all columns of a trial. The union bound over the polynomially many possible positions of the first failure gives probability $n^{-\omega(1)}$. In the absence of failure the bounds of \cref{sec:reduction} hold simultaneously and lie below the cap for sufficiently large $n$.

Verify the edge identifiers, color range, and uniqueness of the vertex--color pairs by sorting. On a failed check, lack of progress, or timeout, run the constructive fan algorithm~\cite{MG} from the uncolored graph. This polynomial-time fallback also covers bounded input sizes and contributes negligibly to both expectations.
\end{document}